\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]

\hypersetup{
  pdftitle={Wave Selection at Fixed Dispersion and Conserved Masses},
  pdfauthor={Kerem Kat},
  pdfsubject={Enzyme networks, diffusion contrast, Hopf bifurcation and wave selection}
}

\newtheorem*{selectionprinciple}{Theorem A}

\newcommand{\R}{\mathbb R}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\eps}{\varepsilon}

\title{Wave Selection at Fixed Dispersion and Conserved Masses}
\author{Kerem Kat\\[2pt]\small Independent Researcher\\\small\texttt{keremkat@gmail.com}\\
  \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Can the growth rates and frequencies of every spatial mode determine
which waves are stable near a Hopf bifurcation? We consider mass-action
enzyme cycles with diagonal diffusion. When the substrate and complex
on each arm of a two-state cycle diffuse equally, fixing the dispersion
polynomial, diffusivities and masses at a simple wave onset leaves at
most four positive realizations. We construct four for which three
Neumann bifurcations are supercritical and one is subcritical. On a
circle another set of four selects different stable waves, including
a standing wave that coexists with a stable equilibrium. We compute
the cubic and quintic coefficients on the fixed-mass space and verify
the required signs by exact arithmetic. A larger connected network
allows independent choices of criticality at arbitrarily many bands.
\end{abstract}

\tableofcontents
\section{Introduction}

A linear instability identifies a wavelength and a time scale. It
does not generally determine the nonlinear terms that control the
emerging wave. In a mass-action model, however, the same binding
rates enter the linear and quadratic terms. Can the ambiguity persist
when the entire dispersion polynomial and all conserved masses are
known?

At a positive equilibrium suppose we know the diagonal diffusion
matrix $D$ and the eigenvalues of $J-mD$, with multiplicities, for
every squared wave number $m$. Here $J$ is the reaction Jacobian.
Equivalently we know $D$ and the polynomial $f(z,m)=\det(zI-J+mD)$.
A \emph{realization} specifies the positive rate constants and the
positive equilibrium that produce these data. We begin with two
substrate states linked by opposite reactions, each mediated by
its own enzyme.

\begin{selectionprinciple}[Opposite criticalities at fixed dispersion]
For a two-state cycle with each substrate as mobile as its outgoing
complex, some fixed dispersion polynomial, diffusivities and masses
admit exactly four positive realizations. At the same simple first-mode
Neumann crossing, three yield supercritical stable standing waves and
one yields subcritical unstable waves.
\end{selectionprinciple}

Why four? Under this mobility assumption, at a simple transverse
crossing with stable complement on the mass leaf, the data fix six
combinations of rates. At unit catalytic current the two binding
rates can still vary over a rectangle. In common coordinates all
these realizations have the same linearized equations, and their
real Hopf cubic is a polynomial of degree at most two on the rectangle
(Theorem~\ref{thm:one-dispersion-range}).

Prescribing the substrate total fixes the current. Each enzyme
total then leaves at most two choices on its arm
(Proposition~\ref{prop:one-inverse-masses}). The example proving
Theorem~A attains the resulting bound of four. Even measuring
either complex alone can leave the sign undetermined, whereas one
weighted sum of the two concentrations identifies the realization
(Section~\ref{sec:four-realization-cubics}).

On a circle the first mode can also travel. In a second example
with four realizations, two select travelling waves and two select
standing waves. In just one of the latter, a stable standing wave
coexists locally with the stable uniform state
(Theorem~\ref{thm:four-selection} and Figure~\ref{fig:fixed-selection}).
The ambiguity grows with the graph. For any $b$ we construct a
connected network with at least $2^b$ realizations, one for each
choice of criticalities at $b$ bands
(Theorem~\ref{thm:independent-hopf-signs}).

\paragraph{Relation to linear and nonlinear criteria.}
Linear criteria for oscillatory instability include the three-species
tests of Hata et~al.~\cite{HataNakaoMikhailov2014} and the general matrix
conditions of Villar-Sep{\'u}lveda and Champneys~\cite{VillarSepulvedaChampneys2023}. The amplitude
equations of Villar-Sep{\'u}lveda and Champneys~\cite{VillarSepulvedaChampneys2024} explain how
nonlinear coefficients select waves. We ask which of these coefficients
can change within one set of measured linear data. To follow a
continuous change of sign we allow an enzyme total to vary between
realizations in Sections~\ref{sec:one-isospectral}--\ref{sec:isospectral-selection}.
Within each realization the bifurcation parameter multiplies diffusion
and leaves all masses fixed.

\section{Directed substrate graphs with private enzymes}
\label{sec:private-graph}

Let a finite strongly connected directed graph have $n$ vertices $i$ and
edges $e:i\to j$. Parallel edges and loops are allowed. Each edge has its own
free enzyme and its own complex, with reactions
\[
 S_i+E_e\ \mathop{\rightleftharpoons}^{a_e}_{b_e}\ C_e
         \ \xrightarrow{k_e}\ S_j+E_e,
 \qquad a_e,b_e,k_e>0.
\]
Use mass action and constant positive diagonal diffusion $D$ with
entries $d_X$ indexed by species $X$. For the PDE take a connected
bounded smooth domain with homogeneous Neumann conditions.
Write $\langle\cdot\rangle$ for normalized spatial integration or
the identity in the ODE. Fix positive masses
\[
 M=\left\langle\sum_i S_i+\sum_e C_e\right\rangle,\qquad
 R_e=\langle E_e+C_e\rangle .
\]
Each enzyme must occur on just its assigned edge. The two opposite
edges on two vertices give the one-site modification cycle. In a
multisite chain with shared enzymes the private totals $R_e$
would generally fail to be conserved.

Explicitly, on $e:i\to j$ put $F_e=a_e S_i E_e$. The field
$\mathcal F$ consists of
\[
 \mathcal F_{C_e}=F_e-(b_e+k_e)C_e=-\mathcal F_{E_e},\qquad
 \mathcal F_{S_i}=\sum_{e:\,j\to i} k_e C_e+
          \sum_{e:\,i\to j}(b_e C_e-F_e).
\]
The PDE for the concentration vector $c$ is
$c_t=D\Delta c+\mathcal F(c)$, and the ODE omits the diffusion term.
The affine constraints on the averages specify the mass leaf.
The displayed conservation laws are complete. Indeed any conserved
linear functional must assign to $C_e$ the sum of its coefficients
on $S_i$ and $E_e$ by binding, and likewise on $S_j$ and $E_e$ by
catalysis. Strong connectivity therefore gives one common coefficient
on substrates, and the enzyme coefficients may be chosen independently.

\section{Hopf bifurcation with the masses fixed}
\label{sec:pdehopf}

From now on take the interval $(0,\pi)$ with Neumann conditions,
except where we specify the circle of length $2\pi$. Let $Z$ have
as its rows the mass covectors in Section~\ref{sec:private-graph}.
For deviations $u$ from a positive equilibrium write
\[
 u_t=D\partial_{xx}u+Ju+\tfrac12 H(u,u),\qquad
 X=\{u\in L^2:Z\langle u\rangle=0\}.
\]
The Hessian $H$ is a constant symmetric bilinear map, since only
association is nonlinear. The modal matrices are $L_k=J-k^2D$.
On the mean mode take $L_0=J|_{\ker Z}$ throughout. A multiplier
of diffusion, when present, is included in $D$ in this section.

\begin{proposition}[Local reduction and stability]\label{prop:pdehopf}
Suppose the data vary smoothly, the matrix $L_1$ has a simple pair
$\pm i\omega$ with $\omega>0$ crossing transversely in one parameter,
and the remaining spectrum on $X$ is strictly stable.
There is an attracting local reduction of any prescribed finite
smoothness in $H^1\cap X$. For Neumann conditions it has real
dimension two. Normalize eigenvectors of $L_1$ for $i\omega$ by
$p^Tq=1$, with $p^T$ the left row. In the coordinate with first-order
profile $(zq+\bar z\bar q)\cos x$, write $c_3$ for the coefficient
of $z|z|^2$ in Hopf normal form. With $b=H(q,\bar q)$, $d=H(q,q)$,
\begin{equation}\label{eq:cosine-cubic}
\begin{aligned}
 c_3=\tfrac14 p^T\big[&
 -2H(q,L_0^{-1}b)-H(q,L_2^{-1}b)\\
 &+H(\bar q,(2i\omega I-L_0)^{-1}d)
 +\tfrac12H(\bar q,(2i\omega I-L_2)^{-1}d)\big].
\end{aligned}
\end{equation}
A negative real part gives positive standing stripes on the side
of positive linear growth, locally exponentially orbitally stable
on their mass leaf. A positive real part gives unstable stripes on
the other side. On the circle the same spectral hypotheses on the
matrices give an $O(2)$-equivariant reduction of real dimension four,
whose reflection-fixed subsystem has the Neumann coefficient above.
\end{proposition}

\begin{proof}
Both the reaction and the spatially integrated diffusion preserve
$X$. Only the mean is constrained, and $ZH=0$. The linearization
on $X$ with the corresponding $H^2$ boundary conditions generates
an analytic semigroup with compact resolvent by the Fourier expansion
and bounded perturbation by $J$. Its shifted square-root domain is
$H^1\cap X$. The nonlinear term is smooth there because $H^1$ is
an algebra in one dimension. The real parts on mode $k$ are bounded
above by $\|J\|_2-k^2\min_j D_{jj}$. This gives a uniform stable gap
on the complement for nearby parameters, by continuity on the
finitely many remaining modes. In the simple Neumann case no other
integer multiple of $i\omega$ lies in the spectrum. These conditions
give the parabolic Hopf bifurcation \cite[Theorem~I.8.2]{Kielhofer2012}.

For the dynamical assertion use the local invariant manifold
construction of Henry~\cite[Theorems~6.1.2 and~6.1.7, Corollary~6.1.5]{Henry1981}. The spectral
projection is a smooth finite-mode projection. For each required
order, shrink the parameter neighborhood so that the growth bound
in either time direction on its range, multiplied by that order,
lies below the complementary decay rate. A smooth cutoff in the
squared $H^1$ norm makes the nonlinear Lipschitz bound arbitrarily
small. The semigroups also have the required smooth dependence on
the parameters. Indeed, differentiating the mode exponentials by
Duhamel gives bounds on high modes by a polynomial in
$t(1+k^2)$ times $\exp(-c k^2t)$ for some $c>0$, uniformly
for $t\ge0$. This gives the local attracting graph and exponential
decay transverse to it. On the circle the two spatial harmonics
$e^{\pm ix}$ double the dimension. The projection, cutoff and
graph construction commute with reflection and translation.
Even periodic profiles restrict to Neumann profiles.

On the Neumann center manifold the quadratic forcing has only
spatial modes zero and two, since $\cos^2x=(1+\cos 2x)/2$.
The mean and second spatial coefficients multiplying $|z|^2$
are $-L_k^{-1}b/2$ for $k=0,2$. Those multiplying $z^2$ are
$(2i\omega I-L_k)^{-1}d/4$. Pair these responses with the
first-order profile using $H$, project by $p^T$ and use the factor
$1/2$ of the first cosine in $\cos x\cos 2x$. This gives
\eqref{eq:cosine-cubic}. Equivalently, if some linear variables are
eliminated analytically, the resonant projection is the residue of
the corresponding resolvent. For a scalar equation $D(z)u=f$ with
a simple zero at $z_*$ this divides the forcing by $D'(z_*)$,
as follows by taking the Laurent coefficient at that pole.

With $\lambda$ the real part of the critical eigenvalue as local
parameter, the radial equation to leading orders is
$\dot r=r(\lambda+\Rea(c_3)r^2+o(|\lambda|+r^2))$.
The nonzero small branch has radial exponent
$2\Rea(c_3)r^2+o(r^2)$. The transverse gap transfers this stability
test to the PDE. Time translation supplies the neutral direction.
The embedding of $H^1$ into continuous functions keeps sufficiently
small solutions positive, and the leading harmonic makes them
spatially nonconstant.
\end{proof}

\section{A necessary phase inequality for the two-state cycle}
\label{sec:one-site-isolation}

The inverse calculation will divide by differences of mobilities.
We first show why a neutral oscillation forces these differences to
be nonzero in the cases we use.
On arm $j=0,1$ let $a_j,e_j,b_j$ denote the positive diffusivities of
$S_j,E_j,C_j$, respectively. In this section the kinetic constants are
$k_j^+$ for binding, $u_j$ for unbinding and $c_j$ for catalysis.
Write $x_j=k_j^+E_j^*$ and $y_j=k_j^+S_j^*$ for the two derivatives
of the binding rate at equilibrium. The eight positive parameters
$(x_j,y_j,u_j,c_j)_{j=0,1}$ are independent. At unit catalytic current
on each arm take
\[
 f_j=1+u_j/c_j,\qquad
 (S_j^*,E_j^*,C_j^*)=(f_j/x_j,f_j/y_j,1/c_j),\qquad
 k_j^+=x_jy_j/f_j .
\]
The resulting masses are fixed through each bifurcation. Let $J$ be
the reaction Jacobian and $D$ the diagonal of mobilities.

On the homogeneous mass tangent let $v_j$ be the perturbations of
the complexes and let $w$ be the perturbation of $S_0+C_0$.
Then $\dot w=-c_0 v_0+c_1 v_1$ and
$\dot v_j=(-1)^j x_j w-(x_j+y_j+u_j+c_j)v_j$.
The derivative of $w^2+\sum_j(c_j/x_j)v_j^2$ is strictly negative
unless both $v_j$ vanish. The only invariant trajectory there is zero,
so the restriction is Hurwitz.

Put
\[
 \begin{aligned}
 p_j&=a_jb_j,& \Sigma_j&=a_j+b_j,& \Gamma_j&=p_j-e_j \Sigma_j,\\
 P_j(s)&=(s+a_j)(s+b_j),&
 R_j(t)&=e_jp_j+(\Sigma_j-e_j)t,&
 Q_j(t)&=(t+a_j^2)(t+b_j^2).
 \end{aligned}
\]

\begin{lemma}
If $J-\mu D$ has eigenvalue $i\mu\sqrt t$ with $t,\mu>0$, the arms can
be ordered as $(\ell,u)$ so that
\begin{equation}\label{eq:one-site-phase}
 t<\Gamma_\ell,\qquad R_u(t)<0,\qquad
 \Phi(t)=(\Gamma_\ell-t)(-R_u(t))-R_\ell(t)(t-\Gamma_u)>0 .
\end{equation}
Here $\ell$ denotes the arm with negative binding angle and $u$
the one with positive binding angle. A strict solution requires
$e_u>\Sigma_u$ and $\rho_u=e_u p_u/(e_u-\Sigma_u)<t<\Gamma_\ell$,
so only one ordering can qualify.

\end{lemma}
\begin{proof}
For $\mu>0$ put $z=\mu s$ for the spectral
variable. Elimination of free enzyme and substrate in the two
eigenvector equations for each complex gives the normalized loop
\[
 N_\ell N_u=1,\qquad N_j=1+\mu F_j,\qquad
 F_j=g_jG_j(s)+A_j(s+a_j)+B_j(s+b_j)+\mu K_jP_j(s),
\]
where
\[
 G_j=\frac{P_j}{s+e_j},\qquad
 g_j=\frac{y_j}{x_jc_j},\quad
 A_j=\frac{1+u_j/c_j}{x_j},\quad B_j=\frac1{c_j},\quad
 K_j=\frac1{x_jc_j}<A_j B_j.
\]
Indeed an eigenvector with complex component $v_j$ has free enzyme
component $-(s+b_j)v_j/(s+e_j)$. Substitution in the binding row
and then in the substrate-plus-complex balance gives
$c_j N_jv_j=c_{j'}v_{j'}$, where $j'$ is the opposite arm.
The eliminated pivots are nonzero near the imaginary axis for
$\mu>0$, preserving algebraic multiplicity. For real $s\ge0$ each
module exceeds one.

\emph{Necessity of strict phase separation.}
We use
\[
 G_j(i\sqrt t)=\frac{R_j(t)+i\sqrt t(t-\Gamma_j)}{e_j^2+t}.
\]
At a loop root with $t>0$, some module must have nonpositive
imaginary part. This forces $t<\Gamma_\ell<p_\ell$ on that arm.
Its real part then exceeds one, so equality of the imaginary
part to zero would force the other module to be real and less
than one, an impossibility by the same reasoning. Thus
$V=N_\ell-1$ lies strictly between $G_\ell$ and the positive
real axis in angle, since $p_\ell>t$ places all its other summands
in the first quadrant. Write $W=N_u-1=\mu g_u G_u+X$.
The nonbinding part $X$ satisfies
\[
 \operatorname{Im}X>0,\quad
 \Rea X+(\operatorname{Im}X)^2
 \ge \mu(A_u a_u+B_u b_u)+\mu^2\{K_u p_u+
 [(A_u+B_u)^2-K_u]t\}>0 .
\]
Since $V=-(W+|W|^2)/|1+W|^2$, we have
$\Rea W+|W|^2<0$. If $\Rea G_u\ge0$, then
$\Rea X<0$ would imply $t>p_u>\Gamma_u$, so
$\operatorname{Im}G_u>0$ and the displayed inequality gives a
contradiction. Hence $\Rea G_u<0$ and $\operatorname{Im}G_u>0$.
Now $|W|^2\ge(\operatorname{Im}X)^2$, so
\[
 \operatorname{Im}\big(\overline{G_u}(W+|W|^2)\big)
 =\Rea G_u\,\operatorname{Im}X
  -\operatorname{Im}G_u\,(\Rea X+|W|^2)<0 .
\]
It follows that
$\arg G_\ell<\arg V<\arg(-G_u)<0$,
which gives $\Phi>0$.
\end{proof}

\subsection{Prescribing a crossing for the periodic problem}
\label{sec:prescribed}
Later we will need a crossing with a known frequency while the
quadratic terms vary. We record the linear calculation here.
Choose $R>7+4\sqrt3$.
Use $j=1,2$ for the
ordered arms $\ell,u$, with common substrate and complex mobilities
$(d_1,d_2)=(R,1)$ and free enzyme mobilities $(e_1,e_2)=(1,R)$.
Write
\[
 \omega=\sqrt R,\quad z=i\omega,\quad K=R^2-14R+1,\quad
 \rho=R+1/R-14=K/R>0 .
\]
At unit diffusion multiplier the phase variable in
\eqref{eq:one-site-phase} is $t=\omega^2$.

Use the $r=1$ member of the family in Section~\ref{sec:isospectral-selection}.
Take $x_j=c_j=1/\eps$, $u_j=4/\eps$, $y_j=g_j/\eps^2$ and vary the
two gains $g_j$. Their limiting values are
\[
 p=\frac{(R-1)K}{R(R+1)^2(3R-1)},\qquad
 q=\frac{(R-1)K}{(R+1)^2(R-3)},\qquad a=1/p,\quad b=1/q.
\]
At $\mu=1$ the limiting loop difference is
$(1+g_1 A)(1+g_2 B)-1$, where $A=(z+R)^2/(z+1)$ and
$B=(z+1)^2/(z+R)$. At $(p,q)$ it vanishes and its real Jacobian
determinant in the two gains is $\omega(R-1)K/(R+1)^2>0$. The finite
modules are analytic in $\eps$ at zero, so positive real analytic
gains $g_1(\eps),g_2(\eps)$ keep this exact crossing for all
sufficiently small $\eps>0$.

For a mode of strength $m=\mu k^2$ and spectral parameter $w$ put
$U=w+m$, $V=w+Rm$. The two normalized modules are
\[
 N_1=1+g_1 V^2/U+6\eps V+\eps^2 V^2,\qquad
 N_2=1+g_2 U^2/V+6\eps U+\eps^2 U^2.
\]
Direct elimination gives
$\eps^4\det(wI-J+mD)=UV(N_1 N_2-1)$ for the normalized $D$.
After division by $g_1g_2$ the limit is
\[
 P(m,w)=U^2V^2+aU^3+bV^3 .
\]
In particular $P(1,z)=0$ and all coefficients of $P(m,w)$ are
positive at $m>0$. The quotient at $m=1$ by $w^2+R$ is a quadratic
with positive coefficients, so the pair is simple and the other roots
are strictly stable. For $m>0$ the third leading Hurwitz determinant
of the polynomial $P(m,ms)/m^3$ in $s$ is
\[
 \frac{R(R+1)^4(m-1)}{K^2}
       \big(2Km+3(R+1)^2\big)^2 .
\]
It is strictly positive above one, implying a positive second
determinant there by the quartic formula. The derivative of the
critical real part at $m=1$ is
\[
 \Rea\frac{-P_m(1,z)}{P_w(1,z)}
 =-\frac{(R+1)\rho(5\rho+48)}
          {2(\rho^3+65\rho^2+1008\rho+4608)}<0 .
\]
The slope persists by analytic dependence. On bounded $m$ the two
fast roots, multiplied by $\eps^2$, tend to $-p,-q$ by the scaled
six-dimensional matrix. The other four roots converge with multiplicity
to the quartic roots by polynomial convergence on bounded $w$.

For unbounded $m$, the phase inequality confines
$t=(\operatorname{Im}w/m)^2$ to a compact subinterval of $(0,\infty)$.
The real part of $V^2/U$ divided by $m$ is strictly positive there
since $t\le R^2-2R$. Also the imaginary part of $U^2/V$ divided by
$m$ is bounded below by a positive constant. The remaining terms
of $N_1$ have positive real part and those of $N_2$ have nonnegative
imaginary part for positive frequency. Thus $|N_1N_2|$ grows at
least quadratically in $m$ uniformly for small $\eps$.
Any further neutral mode at $m>1$ would
therefore limit to a quartic neutral point with $m\ge1$. The only
possibility is the simple crossing at one, locally unique by its
nonzero slope. Large-$m$ stability now gives stability for all $m>1$.
The mean on the mass tangent is Hurwitz. Thus the original finite
system has just the required critical pair.

\section{What does the dispersion polynomial determine?}
\label{sec:one-isospectral}

We now fix the whole linear dispersion relation. Consider first
the two-state cycle of Theorem~\ref{thm:one-isospectral}, with
diffusivities $(100,1,100)$ and $(1,100,1)$ for substrate, free
enzyme and complex on the respective arms. Vary a common diffusion
multiplier $\mu$. At $\mu=1$ the first Neumann mode crosses at
$\pm5i$ in both realizations below, and increasing $\mu$ moves the
pair to the left. The three masses agree.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Kinetic parameter $r$ & Small standing waves & Orbital stability\\
\midrule
$2$ & $\mu<1$ & stable\\
$14/5$ & $\mu>1$ & unstable\\
\bottomrule
\end{tabular}
\end{center}
How can the branches lie on opposite sides of the very same crossing?
We first identify the kinetic parameters that are invisible to the
dispersion polynomial. We then impose the masses and show how the
two choices in the table survive these additional constraints.

\subsection{Which reaction rates can vary?}

Return to the one-site kinetics of Section~\ref{sec:one-site-isolation}.
Number the arms $0,1$ and assume that on each arm the substrate
and complex have the same mobility $a_i=b_i$. The enzyme has
mobility $e_i$. Write $k_i$ for the binding rate $k_i^+$,
$c_i$ for catalysis and $M_i$ for the enzyme total denoted by
$R_e$ in Section~\ref{sec:private-graph}. The data in the inverse problem are
the assigned mobilities and the \emph{entire} bivariate polynomial
$f(z,m)=\det(zI-J+mD)$, including the conservation roots at $m=0$.
At diffusion multiplier $\mu$ the first mode samples $m=\mu$.
We first allow the masses to vary with the kinetics and then prescribe
all three. For each realization the masses stay fixed as the diffusion
multiplier varies. The exact calculations in this section and the next
can be reproduced with \texttt{make wave-classification-verify}.

\begin{theorem}[The range of the Hopf cubic at fixed dispersion]
\label{thm:one-dispersion-range}
Suppose the data come from a positive realization. Fix a simple
transverse first-mode Hopf crossing of its dispersion relation on
$(0,\pi)$ under Neumann conditions.
Assume the remaining spectrum on the mass leaf is strictly stable.
The data determine, separately for both arms,
\[
 P_i=x_i c_i,\qquad L_i=x_i+c_i+u_i,\qquad y_i .
\]
Here $P_i$ denotes a constant, distinct from the polynomial notation
of Section~\ref{sec:one-site-isolation}. Write $c_i^-<c_i^+$ for
the two roots of $c^2-L_i c+P_i=0$. At unit catalytic current the
possible association constants $k_i$ fill exactly the open rectangle
\[
 \mathcal K=\prod_{i=0}^1 (y_i c_i^-,y_i c_i^+).
\]
In common coordinates the real Hopf cubic is a polynomial $Q(k_0,k_1)$
of degree at most two, computable from the data. A nondegenerate
supercritical realization exists exactly when
$\min_{\overline{\mathcal K}}Q<0$, and a nondegenerate subcritical
one exactly when $\max_{\overline{\mathcal K}}Q>0$.
These sign criteria also allow arbitrary positive catalytic current.
\end{theorem}

\begin{proof}
\emph{A common linearized system.}
For deviations from equilibrium use coordinates
\[
 W_i=\delta(S_i+C_i),\qquad V_i=c_i\delta E_i,\qquad H_i=c_i\delta C_i .
\]
The diffusion matrix is unchanged by this transformation. For
$j=1-i$ the reaction part in these coordinates is exactly
\begin{equation}\label{eq:one-current}
\begin{aligned}
 \dot W_i&=H_j-H_i,\\
 \dot H_i&=P_iW_i+y_iV_i-L_iH_i+
              (k_i W_i-(k_i/c_i)H_i)V_i,\qquad
 \dot V_i=-\dot H_i .
\end{aligned}
\end{equation}
Indeed binding and unbinding cancel in $\dot W_i$, and the nonlinear
association rate is $k_i\delta S_i\delta E_i$. Only the means of
$W_0+W_1,V_0+H_0,V_1+H_1$ are constrained to vanish.

\emph{Recovering the six linear coefficients.}
Set $A_i=z+a_i m$, $B_i=z+e_i m$. Eliminating $W_i,V_i$ from
the linear pencil in \eqref{eq:one-current} gives
\[
 f=\prod_{i=0}^1\left[(A_i^2+L_i A_i+P_i)B_i+y_i A_i^2\right]
    -P_0P_1 B_0B_1 .
\]
The identity extends polynomially across any divisions.
By the strict phase test \eqref{eq:one-site-phase}, after ordering
the arms, $a_0^2-2a_0e_0>t>e_1a_1^2/(e_1-2a_1)$ with $e_1>2a_1$.
Thus $a_0>a_1$ and $a_i\ne e_i$ for each $i$.

Let $f_j$ be the homogeneous part of total degree $j$ in $z,m$,
and set $U_i=L_i/A_i+y_i/B_i$. The known ratios are
\[
 \frac{f_5}{f_6}=U_0+U_1,\qquad
 \frac{f_4}{f_6}=U_0U_1+\sum_i P_i/A_i^2,\qquad
 \frac{f_3}{f_6}=P_0 U_1/A_0^2+P_1 U_0/A_1^2 .
\]
Take partial fractions in $z$ with $m=1$. If all four poles are
distinct the first ratio recovers both $U_i$, then the second gives
the $P_i$. If $B_0=B_1$, the first recovers both $L_i$, the double
poles of the second give $P_i$, and the double pole at $A_i=0$ of
the third gives $P_i U_{1-i}(-a_i)$ and hence $y_{1-i}$.
If $B_0=A_1$ is the only coincidence, the first gives $L_0,y_1$
and $L_1+y_0$. The double poles at $A_0=0$ of the second and third
give $P_0$ and $P_0 U_1(-a_0)$, hence $L_1$. This determines both
$U_i$ and then $P_1$. Exchanging indices handles the reverse case.

Finally let $B_0=A_1$ and $B_1=A_0$. Use $A=A_0,B=A_1$ as independent
coordinates. In descending powers of $A$ the coefficients of $f_3$ are
\[
 (C,F,G,K)=(P_1y_0,P_1L_0,P_0L_1,P_0y_1).
\]
The coefficient of $A^2B^2$ in $f_4$ is $(FG+CK)/(P_0P_1)$, giving
the product. The coefficients of $A^3B,AB^3$ are respectively
$P_1+CG/(P_0P_1)$ and $P_0+KF/(P_0P_1)$. This recovers each $P_i$
and completes the inverse in every case.

\emph{Exact freedom of the nonlinear terms.}
At unit current $u_i=L_i-c_i-P_i/c_i>0$ gives precisely the open
interval $(c_i^-,c_i^+)$. Conversely every such choice with
$x_i=P_i/c_i$ realizes the data by the steady-state formulas of
Section~\ref{sec:one-site-isolation}. The identities
\[
 k_i=\frac{y_i}{L_i/P_i-1/c_i},\qquad
 \frac{k_i}{c_i}=\frac{L_i}{P_i}k_i-y_i
\]
show that $k_i$ decreases from $y_i c_i^+$ to $y_i c_i^-$.
The second derivative of \eqref{eq:one-current} is affine in these
two independent parameters. In these coordinates the linear operator,
normalized eigenvectors and mean projection are fixed. One may
normalize the right eigenvector by its $H_0$ component. If this
component vanishes, the $V_0$ and $H_0$ rows force $V_0=W_0=0$,
the $W_0$ row forces $H_1=0$, and the other components follow.
Each term of \eqref{eq:cosine-cubic} uses the second derivative twice
and otherwise only the fixed linear data. This proves the asserted
degree bound. At common current $\alpha>0$ all
concentrations scale by $\alpha$ and both association constants by
$\alpha^{-1}$. The cubic therefore scales by $\alpha^{-2}$.
To find its extrema on the closed rectangle evaluate at vertices,
stationary points on edges, and solutions of the linear gradient
equations in the interior. On a stationary affine set the polynomial
is constant. Density of the open rectangle proves the strict sign
tests, even when an extremum is on the boundary.
\end{proof}

\begin{proposition}[At most four realizations with prescribed masses]
\label{prop:one-inverse-masses}
Under the hypotheses of Theorem~\ref{thm:one-dispersion-range},
suppose also that the total substrate and the two total enzyme
concentrations $M,M_0,M_1$ are specified as spatial averages.
There are at most four positive realizations, counting the
equilibrium as part of the realization. The possible Hopf signs
are obtained by evaluating $Q$ at the corresponding unit-current
points.
\end{proposition}
\begin{proof}
At common catalytic current $\alpha$ the equilibrium obeys
\[
 S_i^*+C_i^*=\alpha L_i/P_i,\qquad
 E_i^*+C_i^*=\frac{\alpha}{y_i c_i}(L_i+y_i-P_i/c_i).
\]
Thus $\alpha=M/(\sum_i L_i/P_i)$ is determined. Put $x_i=P_i/c_i$.
The enzyme constraint on arm $i$ becomes
\[
 x_i^2-(L_i+y_i)x_i+P_i y_i M_i/\alpha=0 .
\]
Keep each distinct positive root with $c_i^-<P_i/x_i<c_i^+$.
Any combination of the surviving choices reconstructs a unique
positive realization by the formulas above, with association constants
divided by $\alpha$. The cubic scales by $\alpha^{-2}$.
\end{proof}

\subsection{Sharpness of the four-realization bound}
\label{sec:four-realization-cubics}

To attain the bound, choose two admissible values of $x_i$ summing
to $L_i+y_i$ on each arm. The quadratic above then gives the same
enzyme total for either choice. The remaining task is to place the
four pairs on both sides of the zero set of the Hopf cubic.

\begin{theorem}[Four realizations of one dispersion polynomial]\label{thm:four-realization-cubics}
On the Neumann interval $(0,\pi)$ take the diffusion matrix
\[
 \mu\diag(1000,1,1000,1,30,1)
\]
in the order $(S_i,E_i,C_i)$ on each arm $i=0,1$.
There exist a dispersion polynomial and three conserved masses
with exactly four positive realizations. At $\mu=1$ all four have the
same simple first-mode crossing at $\pm30i$, with negative crossing
speed and strictly stable complement on the mass leaf.
Three realizations give supercritical stable small standing waves
and one gives subcritical unstable ones.
\end{theorem}

\begin{proof}
Set $L=10^{10}$, $Y=L/2$ and take unit catalytic current. Write $a_i,e_i$
for the substrate and enzyme diffusivities at $\mu=1$. At $z=30i$ set
\[
 A_j=z+a_j,\qquad B_j=z+e_j,\qquad
 U_j=A_j+A_j^2\left(1/L+1/(2B_j)\right).
\]
Define $p_0,p_1$ by taking real and imaginary parts of
$U_1p_0+U_0p_1=-U_0U_1$. This nonsingular rational system gives
$0<p_j<L/1000$. Put $P_j=Lp_j$. Independently on each arm choose
\[
 \begin{gathered}
 x_j/L\in\{51/100,99/100\},\qquad y_j=Y,\qquad c_j=P_j/x_j,\\
 u_j=L-x_j-c_j,\qquad k_j=YP_j/(L-x_j).
 \end{gathered}
\]
Here $k_j,u_j,c_j$ are the association, unbinding and catalytic rates.
All are positive, since $c_j<L/510$. The equilibrium is
$(S_j^*,E_j^*,C_j^*)=(Y/k_j,x_j/k_j,1/c_j)$.
Direct substitution gives
\[
 S_j^*+C_j^*=L/P_j,\qquad
 M_j=E_j^*+C_j^*=\frac{x_j(L+Y-x_j)}{P_jY}.
\]
The two allowed $x_j$ sum to $L+Y$. Thus all four choices give
the same masses. Since $P_j,L,Y$ are fixed, \eqref{eq:one-current}
gives the same linear pencil for all four.
The loop equation at the proposed crossing reduces to
$(p_0+U_0)(p_1+U_1)=p_0p_1$.

The following exact arithmetic is replayed by
\path{code/four_realization_cubics.py}. For the common reaction matrix
$J$ and mobility matrix $D$ at $\mu=1$, put
$f(z,m)=\det(zI-J+mD)$. The homogeneous mass restriction and
$f(z,1)/(z^2+900)$ have positive leading Hurwitz minors.
For $f(z,1+t)$ every leading Hurwitz minor has strictly positive
coefficients except that the fifth and sixth have zero constant terms.
Thus all $m>1$ are stable. At $(30i,1)$ the real part of $-f_m/f_z$
lies in $(-0.049,-0.048)$. Proposition~\ref{prop:one-inverse-masses} applies
and the four realizations exhaust the possibilities.

For clarity, let $q,p$ be right and transposed left eigenvectors of
$J-D$ at $30i$, with $q_{H_0}=1$, $p^Tq=1$. Write $\mathcal B$ for
the Hessian of the reaction field in current coordinates.
For $l=0,2$ compute
\[
 h_l=(l^2D-J)^{-1}\mathcal B(q,\bar q)/2,\qquad
 g_l=(60iI+l^2D-J)^{-1}\mathcal B(q,q)/4
\]
with the constrained inverse for $h_0$. With the ordinary cosine
normalization the cubic is
\[
 \mathcal C=p^T[\mathcal B(q,h_0+h_2/2)+
                     \mathcal B(\bar q,g_0+g_2/2)].
\]
The exact floors of $\Rea\mathcal C$, with rows indexed by $x_0/L$
and columns by $x_1/L$ in increasing order, are
\[
 \begin{pmatrix}-133&3319\\-514726&-511185\end{pmatrix}.
\]
The verifier reconstructs the physical Jacobian and Hessian separately
for each pair. The signs and crossing direction give the stated local
conclusions by the Neumann Hopf theorem.
\end{proof}

\begin{corollary}[One scalar observation]
Under the hypotheses of Proposition~\ref{prop:one-inverse-masses}, a single
data-dependent linear functional of the equilibrium complex
concentrations suffices to identify the realization. In general
zero additional observations do not suffice, even for the cubic sign.
\end{corollary}
\begin{proof}
The common catalytic current $\alpha$ is fixed by the total substrate.
Each admissible catalytic rate $c_j$ gives a distinct
$C_j^*=\alpha/c_j$. On each arm admitting two values, let $b_j$ be the
lower value and $\Delta_j>0$ the difference. One can measure
$\sum_j 2^j C_j^*/\Delta_j$, omitting unambiguous arms. Subtracting
the known offset $\sum_j2^jb_j/\Delta_j$ recovers the binary digits
of the arm choices. If both arms are already determined no measurement
is required. In Theorem~\ref{thm:four-realization-cubics} a row and
a column each contain opposite signs, so neither single-arm
observation suffices in general.
\end{proof}

\subsection{A continuous family through two equal-mass examples}

The two admissible roots on one arm can give opposite Hopf signs.
We now exhibit such a pair inside a continuous family. The
dispersion polynomial stays fixed along the entire family, while
the three masses agree at the two selected parameters.

\begin{theorem}[Opposite criticalities with identical linearized dynamics]
\label{thm:one-isospectral}
There is a positive one-site family indexed by $1\le r\le3$ with
$D=\operatorname{diag}(100,1,100,1,100,1)$, ordered by
$(S_i,E_i,C_i)$ on each arm. At diffusion multiplier $\mu=1$
the first Neumann mode on $(0,\pi)$ crosses at $\pm 5i$, with
negative speed and strictly stable complement on the mass leaf.
The entire linearized PDE in \eqref{eq:one-current} is independent
of $r$. There is a unique $r_*$ in the interior at which the real
cubic vanishes, and this zero is simple. Below $r_*$ the local
standing stripes are supercritical and exponentially orbitally
stable for $\mu<1$. Above $r_*$ they are subcritical and unstable
for $\mu>1$. These statements concern sufficiently small amplitudes
for each fixed nondegenerate $r$. In particular $r=2$ and $r=14/5$
give opposite criticalities with the same three physical masses.
\end{theorem}

\begin{proof}
In the order $(x_i,y_i,u_i,c_i)$ use
\[
 \begin{aligned}
 &(8000r,6400,32000-8000r-8000/r,8000/r),\\
 &(200,Y,U,200),\qquad N=6014026336972797,\\
 &Y=141136246653271032425/N,\qquad
 U=1502161881116216278/N.
 \end{aligned}
\]
Since $r+1/r\le10/3$, all entries are positive. Take common
catalytic current one. Arm zero has $P_0=8000^2,L_0=32000$,
and with $s=1/(4-r)$ one has
$k_0=6400\cdot8000s,\ k_0/c_0=6400(4s-1)$.
Only the nonlinear terms change with $r$ in the common coordinates.

Write $J$ for the matrix of the linear reaction part of
\eqref{eq:one-current} with each triple ordered $(W_i,V_i,H_i)$.
For spatial mode $n$ set $m=\mu n^2$. Exact rational arithmetic in
\path{code/finite_amplitude_isospectral.py} certifies the following
signs. The homogeneous restriction is Hurwitz.
At $m=1$ the polynomial $f$ factors as $(z^2+25)$ times a
Hurwitz quartic and
\[
 -.349<\Rea(-f_m/f_z)(5i,1)<-.348 .
\]
For $m=1+t$ each leading Hurwitz minor of order $j=1,\ldots,6$
has degree $j(j+1)/2$ in $t$, with all coefficients strictly
positive except the vanishing constant terms for $j=5,6$.
Thus every $m>1$ is strictly stable, in particular all higher
Neumann modes for $\mu$ near one. The large modes are uniformly
damped by positive diagonal diffusion.

Compute the cubic $\mathcal C(s)$ by \eqref{eq:cosine-cubic}
at frequency $5$ with $q_{H_0}=1$, $p^Tq=1$ and the Hessian
of \eqref{eq:one-current}. For the mean solves substitute
$W_1=-W_0$ and $V_i=-H_i$. The Hessian is affine in $s$.

Over the Gaussian rationals write
$\Rea\mathcal C(s)=A s^2+B s+C$. Exact arithmetic gives
\[
 49<A<50,\quad -32<B<-31,\quad -1<C<0,\qquad
 \begin{aligned}
 -6&<\Rea\mathcal C(1/3)<-5,\\
 17&<\Rea\mathcal C(1)<18 .
 \end{aligned}
\]
The unique positive root $s_*$ lies strictly between $0.6534$ and
$0.6535$ by direct substitution. The roots have opposite signs,
hence both are simple. Since $s$ increases strictly with positive
derivative, $r_*=4-1/s_*$ is a simple crossing as well.
By Proposition~\ref{prop:one-inverse-masses} the total substrate and
the second enzyme total are constant. The first enzyme total
$r(24/5-r)/6400$ agrees at $r=2$ and $r=14/5$, corresponding to
$s=1/2$ and $s=5/6$ on opposite sides of the root. In fact the same
calculation gives
\[
 -4<\Rea\mathcal C(1/2)<-3,\qquad
  7<\Rea\mathcal C(5/6)<8 .
\]
Thus even prescribing the masses leaves a genuine ambiguity in
criticality. Proposition~\ref{prop:pdehopf} gives the stated sides
and radial stability from the signed speed and cubic. The waves
are positive by proximity to the strictly positive equilibrium.
\end{proof}

\subsection{The criticality switch is a generalized Hopf point}
\label{sec:one-bautin}

Between the two realizations in Theorem~\ref{thm:one-isospectral}
the cubic coefficient vanishes once. To determine which way the
branch bends there we must compute the term of order five in the
amplitude, or equivalently the curvature of the diffusion multiplier
as a function of squared amplitude. Here we allow the first enzyme
total to vary with $r$.

\begin{theorem}[A fold of standing waves in the isospectral family]
\label{thm:one-bautin}
In the family of Theorem~\ref{thm:one-isospectral}, write
$s=1/(4-r)$ and multiply the diffusion by $\mu$. There is exactly
one generalized Hopf point on the critical line $\mu=1$ for
$1/3\le s\le1$. Its coordinate $s_*$ satisfies
\[
 0.65342<s_*<0.65343.
\]
Use ordinary cosines and set the amplitude $a$ equal to the positive
$(1,1)$ coefficient of $H_0$, with space indexed first and the
temporal phase normalized to period $2\pi$. With $h=a^2$ the local
nonconstant periodic solutions
up to time translation have a smooth parameter graph
\[
 \mu(h,s)=1+\kappa(s)h+\eta(s)h^2+O(h^3),
 \qquad
 \kappa(s_*)=0,\quad\kappa'(s_*)>0,\quad\eta(s_*)>0 .
\]
For $s<s_*$ sufficiently close to $s_*$, the graph has a simple fold
at $h>0$. Between the fold value of $\mu$ and $1$, the same system
on the same mass leaf has two small positive periodic standing waves.
The smaller one is orbitally exponentially stable on that leaf, and
the larger one is unstable. At $s=s_*$ the small branch lies on
$\mu>1$ and is unstable.
\end{theorem}

\begin{proof}
\emph{Return to the PDE.}
Use the six transformed perturbation variables of
Theorem~\ref{thm:one-isospectral}, ordered as
$(W_0,V_0,H_0,W_1,V_1,H_1)$. Their mean is in the constant tangent
space $W_0+W_1=V_0+H_0=V_1+H_1=0$. Each $s$ specifies the
corresponding positive equilibrium and masses. The perturbation
coordinates thus give a common phase space even as $s$ varies.
Diagonal Neumann diffusion on $(0,\pi)$ is sectorial, and the reaction
term is smooth on the $H^1$ algebra. A positive time rescaling divides
the equation by $\mu$ if a fixed principal part is desired.
The spectral separation of Theorem~\ref{thm:one-isospectral}
and the reduction in Proposition~\ref{prop:pdehopf} give a
two-dimensional center manifold depending smoothly to any prescribed
finite order on $(\mu,s)$, with exponentially attracting transverse
directions. Nearby periodic orbits lie on it. We use physical time.

Choose the linear coordinate with leading oscillation
$zq\cos x+\bar z\bar q\cos x$, $q_{H_0}=1$, and write
$v=\partial_\mu\Rea\lambda|_{\mu=1}<0$. In polar coordinates the
angular speed is close to $5$. The return after one turn on a radial
section, divided by the initial radius $\rho$ and with one subtracted,
extends smoothly to $\rho=0$. There its $\mu$ derivative at criticality
is $2\pi v/5<0$. The implicit function theorem gives all small
one-turn orbits. A strictly increasing scalar return cannot have a
longer cycle. Normalize the oscillation by its own period and take
the modulus of its first $H_0$ harmonic. This gives
$a=\rho+O(\rho^2)$ with positive derivative. Spatial reflection
$x\mapsto\pi-x$ changes the sign of this harmonic. Equivalently one
may use a reflection-equivariant center chart, obtained by spectral
projection and an equivariant cutoff, for which reflection acts by
$z\mapsto-z$. Then the signed radial graph and period are even in
$\rho$, and the signed harmonic modulus is odd. This gives a smooth
graph in $h$ to the orders used below. Phase translation makes the
harmonic positive. Positivity of every concentration follows by
closeness to the strictly positive equilibrium.

\emph{Fifth-order solvability.}
Let $J$ be the constant reaction matrix in these coordinates,
$M_{jm}=5imI-J+j^2D$ and $B_s$ the second derivative of the
reaction field. Expand the solution in powers of $a$ with coefficient
fields $U_d$ in $\cos(jx)e^{im\theta}$, where $\theta$ has period
$2\pi$. The leading field is
$U_1=(q e^{i\theta}+\bar q e^{-i\theta})\cos x$.
The frequency is $5+\omega_2 a^2+\omega_4 a^4+O(a^6)$.
The Taylor equations are finite at each order since indices add in
time and each cosine product splits equally into the sum and
absolute-difference indices in space. Include both contributions even
when they coincide. At $j=0$ invert on the mass tangent, including
the zero temporal frequency. At $(1,1)$ use the inverse
\[
 \begin{pmatrix}M_{11}&q\\e_{H_0}^{T}&0\end{pmatrix}^{-1}
 \binom{F}{0}=\binom{U}{c}.
\]
Thus $e_{H_0}^{T}U=0$ fixes both phase and amplitude corrections,
and $c=p^TF$ for the bilinear left eigenvector with $p^Tq=1$.
At $(1,-1)$ use conjugacy.

Write $N_d=\tfrac12\sum_{k=1}^{d-1}B_s(U_k,U_{d-k})$.
Solve order two with $N_2$, then order three with $N_3$, using
the border above. Its scalar $c_3$ is the cubic $\mathcal C(s)$ of
Theorem~\ref{thm:one-isospectral}. The full scalar equation at this
order is
\[
 0=c_3-\kappa p^TDq-i\omega_2,
 \qquad f(s)=\Rea c_3(s),\qquad \kappa(s)=-f(s)/v .
\]
At a root of $f$ the computed third-order field therefore solves
the actual equations, since $\kappa=0$ and the removed multiple of
$q$ is just $i\omega_2q$ with $\omega_2=\operatorname{Im}c_3$.
At order four solve with $N_4-\omega_2\partial_\theta U_2$.
The scalar at order five, prior to the new parameter and frequency
terms, is
\[
 c_5=p^T[N_5-\omega_2\partial_\theta U_3]_{11}.
\]
Consequently $\eta(s_*)=-\Rea c_5(s_*)/v$.
Both frequency corrections involving $\omega_2$ are essential for
this normalization. The calculation of $c_5(s)$ away from the zero
of $f$ is only a polynomial extension for exact arithmetic.

\emph{Sign certificate.}
The exact calculation in
\path{code/finite_amplitude_bautin.py} uses $\mathbb Q(i)[s]$.
All inverses are constant and $B_s$ is affine, so the coefficient
at order $d$ has degree at most $d-1$ in $s$. The independently
computed cubic agrees identically with the preceding formula.
The quadratic $f$ is negative at zero and at $0.65342$, and positive
at $0.65343$. It also has positive leading coefficient, so it has
exactly one positive root. Reduce $f'$, $\operatorname{Im}c_3$ and
$\Rea c_5$ modulo $f$. Evaluating each affine remainder at both
rational endpoints gives, respectively,
\[
 32<f'(s_*)<33,\qquad
 133<\omega_2(s_*)<134,\qquad
 85<\Rea c_5(s_*)<86.
\]
These strict comparisons prove the asserted nondegeneracies.
In particular the radial return has nonzero quintic term at
$s_*$ by the nonzero $\mu$ derivative of the divided return and the
positive derivative of the amplitude change. The unfolding has
independent linear and cubic parameters since the critical line
is constant in $s$ and $f'(s_*)\ne0$.

\emph{Fold and stability.}
Locally $\partial_h^2\mu>0$. For $s<s_*$ close to $s_*$,
$\kappa(s)<0$, so the unique turning point is a minimum at
$h=-\kappa(s)/(2\eta(s_*))+O((s-s_*)^2)$. Writing $g_*=\Rea c_5(s_*)$, its value is
\[
 \mu_{\mathrm{fold}}(s)=1+\frac{f'(s_*)^2}{4v g_*}(s-s_*)^2
  +O(|s-s_*|^3).
\]
The graph returns to $\mu=1$ at positive $h$, giving the two orbits in the stated range.
Along this graph differentiate the vanishing divided return.
Its $\mu$ derivative is negative, so its radial derivative has the
sign of $\partial_h\mu$ for $a>0$. The radial multiplier minus one
has that same sign and is small. This proves the claimed stability
and instability, including the transverse modes by the spectral gap.
\end{proof}

\subsection{How far do the local branches extend?}
At the crossing, a perturbation in the critical eigenspace has
constant amplitude in the linearized system. Figure~\ref{fig:time}
shows the opposite nonlinear drifts at the two equal-mass points.
Figure~\ref{fig:continue} follows the periodic solutions with
increasing first harmonic. The computed branch at $s_*$ bends back
after its initial rise, and at $s_*-0.0008$ both sampled extrema
lie below $\mu=1$. These observations illustrate how little of the
branch the local fold theorem may describe. Neither computation
enters the proof.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/isospectral_dynamics.png}
\caption{At $\mu=1$, the same critical perturbation in current coordinates
decays for $r=2$ and grows for $r=14/5$ over forty periods $T=2\pi/5$.
(a) For first cosine coefficient $u_1$, the amplitude $|p^Tu_1|$
starts at $0.025$ and ends near $0.02240$ and $0.03459$, respectively.
(b) The first cosine coefficient of $H_0=c_0\delta C_0$ over the last
three periods. Increasing the cosine cutoff from six to
ten and tightening the relative tolerance from $10^{-7}$ to $10^{-9}$
changes the sampled envelope by less than $2\cdot10^{-6}$.
The integrations in \protect\path{code/plot_isospectral_dynamics.py}
illustrate finite-time behaviour.}
\label{fig:time}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/isospectral_continuation.png}
\caption{Numerical Fourier continuation in
\protect\path{code/isospectral_continuation.py}. At $a=0.032$ the
equal-mass examples give $\mu\simeq0.9889$ and $1.0203$.
At $s_*$ the sampled branch turns near $a=0.025$,
$\mu-1\simeq3.43\cdot10^{-5}$, then returns to $\mu<1$.
At $s_*-0.0008$ the two sampled extrema have
$\mu-1\simeq-7.24\cdot10^{-6}$ and $-6.58\cdot10^{-6}$.
Increasing the cutoff from eight to ten changes $\mu$ by less
than $2\cdot10^{-7}$ on the grid. The additional turn and its
location are not certified.}
\label{fig:continue}
\end{figure}
\section{Coexistence of a stable equilibrium and a stable stripe}
\label{sec:one-site-hysteresis}

The fold in Theorem~\ref{thm:one-bautin} lies on the side where
the equilibrium is unstable. A second family reverses the quintic
sign. Its fold lies on the linearly stable side, giving two distinct
local attractors for the same system and masses. Keep the one-site
model and Neumann interval $(0,\pi)$, with arms $j=0,1$.
Use diffusion multiplier $\mu$ and mobilities
\[
 (a_0,a_1)=(5,1/3),\qquad
 (d_{S_j},d_{E_j},d_{C_j})=(a_j,a_{1-j},a_j).
\]

\begin{theorem}[Two changes of criticality at contrast fifteen]
\label{thm:one-site-hysteresis}
There are positive kinetic and equilibrium data depending smoothly on
$t\in[1/250,20]$ for which $\det(zI-J+mD)$ is independent of $t$
for every $z,m$. The mode-one Hopf crossing at $\mu=1$
has frequency one and moves to the left as $\mu$ increases. All
other eigenvalues on the mass leaf have negative real part.
There are exactly two cubic zeros along this path, one in each of
\[
 I_-=(0.00491,0.00492),\qquad I_+=(17.86,17.87).
\]
Both zeros are simple, with negative quintic radial coefficient.
The criticality is supercritical between the zeros and subcritical
outside. Near either zero there are choices of $t$ and $\mu>1$
giving, simultaneously on the same mass leaf, a stable homogeneous
equilibrium and two distinct positive small standing stripes.
The smaller stripe is unstable and the larger is exponentially
orbitally stable. The total substrate mass stays fixed along the
path in $t$ while one enzyme mass may vary.
For a fixed $t$ the diffusion variation holds both kinetics
and masses fixed.
\end{theorem}

\begin{proof}
\emph{Construction and spectral isolation.}
Set $(w_0,w_1)=(1,t)$ and $\beta_j=251-1/w_j$. Then
$\beta_j>w_j$ by convexity of $w+1/w$ and the endpoint bounds.
Choose unbinding rate $(1/w_j-1/\beta_j)/\eps$, catalytic rate
$1/(\eps\beta_j)$, association rate $w_jg_j/\eps^3$,
and equilibrium concentrations
\[
 (S_j^*,E_j^*,C_j^*)=
 (\eps/w_j,\ \eps^2\beta_j/(w_j g_j),\ \eps\beta_j).
\]
The two catalytic currents are one, and $S_j^*+C_j^*=251\eps$.
The positive gains $g_j$ will
vary analytically near
\[
 (g_0^{-1},g_1^{-1})=(H_0,H_1)=(9633/7,775/63).
\]
Use the scaled deviations $X_j=\delta S_j/\eps$,
$h_j=\delta C_j/(\eps^2\beta_j)$. At spatial strength $m=\mu n^2$
and spectral value $z$ write
\[
 A_j=z+ma_j,\qquad R_j=A_j/A_{1-j}.
\]
Enzyme conservation gives $\delta E_j/(\eps^2\beta_j)=-R_j h_j$.
At the constant space-time coefficient use $R_j=1$ by the mass
constraint. Adding the free and bound substrate equations and
expanding the binding flux gives exactly
\begin{align}
 A_j X_j+(1+\eps\beta_j A_j)h_j-h_{1-j}&=0,\label{eq:hyst-sub}\\
 X_j&=\left(\eps/w_j+\eps^2 A_j+g_jR_j\right)h_j
             +g_j w_j X_j(R_jh_j).\label{eq:hyst-bind}
\end{align}
The last product is taken in physical variables, with the multipliers
acting before multiplication. At the constant coefficient replace
the first two scalar equations in \eqref{eq:hyst-sub} by
$h_0=h_1$ and $\sum_j(X_j+\eps\beta_j h_j)=0$.

For $m>0$ and $A_0 A_1\ne0$ the linear loop condition is
$N_0N_1=1$, where
\[
 N_j=1+251\eps A_j+\eps^2 A_j^2+g_j A_j R_j .
\]
Clearing denominators gives the characteristic polynomial
$A_0 A_1(N_0N_1-1)/\eps^4$ by elimination and the monic
leading coefficient. This polynomial identity holds also at
$A_0 A_1=0$ and at $m=0$. In particular the dispersion polynomial is
independent of $t$ for fixed gains. At $\eps=0$ divide the loop difference by
$g_0g_1 A_0 A_1$. With the stated limiting gains the resulting
equation is
\[
 L(z,m)=1+\sum_j P_j/A_j=0,\qquad P_j=H_j/R_j .
\]
At $(z,m)=(i,1)$ the two complex columns $A_{1-j}/A_j^2$ of the
gain derivative in the inverse gains are real-linearly independent.
The equation holds there. Thus the real implicit function theorem
continues the gains as functions of $\eps$ alone to keep this
exact crossing for all small $\eps>0$.

To verify isolation set $s=m-1$ and $\zeta=z/m$.
Multiplication of $m L(m\zeta,m)$ by
$\prod_j(\zeta+a_j)^2$ gives the quartic
\[
 D=(1+s)(\zeta+5)^2(\zeta+1/3)^2+
 H_0(\zeta+1/3)^3+H_1(\zeta+5)^3 .
\]
At $s=0$ this factors as
$(\zeta^2+1)(9\zeta^2+12592\zeta+14323)/9$. The third Hurwitz
determinant is
\[
 1024s(3840s^2+891736s+50285365)/729.
\]
Together with positive coefficients this gives stability for all
$s>0$. At the crossing $\partial_m\Rea z=-7864/1397881<0$.
These identities are checked by the replay below.

The two fast eigenvalues multiplied by $\eps^2$ tend to
$-g_j$ on bounded $m$, since the leading binding columns
are the enzyme columns and their enzyme submatrix is diagonal.
The other four eigenvalues converge with multiplicity by polynomial
convergence on bounded spectral disks. No imaginary crossing escapes
to $m=\infty$. Indeed the phase test \eqref{eq:one-site-phase}
confines the positive scaled frequency $\operatorname{Im} z/m$
to a compact subinterval of $(0,\infty)$. On this interval
$\Rea(A_0 R_0)/m$ and $\operatorname{Im}(A_1 R_1)/m$ are bounded
strictly below by positive constants by the quadrant conditions
including their endpoints. For the first bound the real contribution
of $\eps^2 A_0^2$ is positive since the squared scaled frequency
is at most $a_0^2-2a_0a_1$. For the second bound all remaining
imaginary contributions are positive. Thus $|N_0N_1|$ grows
at least quadratically with $m$. A zero eigenvalue is excluded
directly by $N_j>1$ at $z=0$. By compactness, simplicity and the
nonzero slope at one, all $m>1$ therefore remain stable for small
positive $\eps$, using diffusion dominance at infinity for each
fixed $\eps$. For $m=0$ the characteristic polynomial at the limit
is proportional to $z^3(z+H_0+H_1)$, and the three conservation
zeros are removed on the mass tangent.

\emph{The periodic reduction and the amplitude gauge.}
For each fixed small positive $\eps$, the reduction of
Proposition~\ref{prop:pdehopf} applies on the mass tangent, including
at cubic degeneracy for the center manifold. The radial section
argument of Theorem~\ref{thm:one-bautin} gives the smooth branch
in squared amplitude $r$ by the transverse crossing. Use as positive
real amplitude $\eta=\sqrt r$ the first ordinary cosine coefficient
at positive time frequency one of $A_0 X_0$, evaluated at the moving
frequency $z=i\Omega$ and $m=\mu$. This coordinate is nonzero
on the critical eigendirection by the loop equations.

Only finite Taylor coefficients of that reduction are needed at
$\eps=0$. Each order uses finitely many harmonics by the product rule.
In \eqref{eq:hyst-sub}--\eqref{eq:hyst-bind} each complementary
linear solve is nonsingular at the limit by the quartic, the mean
constraint and the frequency-one gauge. At the fundamental frequency
the gauge fixes $X_0$ and the remaining scalar equation is divided by
the amplitude. Its two real derivatives in frequency and diffusion
are independent by simplicity and the slope. Thus the Taylor
coefficients extend analytically in $(\eps,t)$ through zero, without
a uniform center-manifold radius. It suffices to compute them using
the limiting equations.

At $\eps=0$ put $F_j=X_j-X_j/(1+w_jX_j)$, equivalently
$F_j=w_jX_j(X_j-F_j)$. Then $h_j=P_j(X_j-F_j)$.
For $\sigma_j=(-1)^j$, solving \eqref{eq:hyst-sub} away from
resonance gives $X=U F$ with
\[
 U_{jk}(z,m)=
 \begin{cases}
  \sigma_j\sigma_k P_k/(A_j L),&m>0,\\
  \sigma_j\sigma_k H_k/(z+H_0+H_1),&m=0.
 \end{cases}
\]
The second expression includes $z=0$ by the mass condition.
At the critical mode the scalar equation instead reads
\[
 L(i\Omega,\mu)\eta=\sum_j\sigma_j P_j(i\Omega,\mu)
                   [F_j]_{1,1},
\]
where the bracket extracts the ordinary cosine and positive
time exponential.

\emph{Third and fifth order.}
Write superscripts in parentheses for coefficients of powers of
$\eta$. Compute at $\mu=1$, using $\Omega=1+\nu\eta^2+O(\eta^4)$.
This gives the cubic at every $t$. For the fifth-order test we
need the resulting higher corrections only at a cubic zero, where
the diffusion multiplier has no second-order change.
The leading positive-frequency cosine coefficient of $X_j$ is
$Q_j=\sigma_j/(i+a_j)$. Start with this mode and its conjugate.
At each order $k=2,\ldots,5$ use
\[
 F_j^{(k)}=w_j\sum_{d=1}^{k-1} X_j^{(d)}
                  (X_j^{(k-d)}-F_j^{(k-d)}),\qquad F_j^{(1)}=0 .
\]
For $k=2,3,4$ the nonresonant coefficient of $X^{(k)}$ at
$\cos(nx)e^{il\theta}$ is
\[
 U(il,n^2)[F^{(k)}]_{n,l}
 +{\bf1}_{k=4}\,il\nu\, U_z(il,n^2)[F^{(2)}]_{n,l}.
\]
At resonance $[X_j^{(3)}]_{1,1}=-i\nu\sigma_j/(i+a_j)^2$
by the gauge, with the opposite frequency conjugate. Put
$J=L_z(i,1)$, evaluating the following multipliers at $(i,1)$.
Define
\[
 C=\frac{\sum_j\sigma_j P_j [F_j^{(3)}]_{1,1}}{J},
 \qquad \nu=\operatorname{Im} C .
\]
At a zero of $\Rea C$, diffusion has no second-order change.
Expanding the scalar equation then gives the quintic test
\[
 B=\frac{1}{J}\left(
   \sum_j\sigma_j\big(P_j[F_j^{(5)}]_{1,1}
                +i\nu P_{j,z}[F_j^{(3)}]_{1,1}\big)
   +\tfrac12\nu^2 L_{zz}\right).
\]
In fact write $\mu=1+d_1 r+d_2 r^2+o(r^2)$ and
$\kappa=-\partial_m\Rea z>0$. Taking real parts after division
by $J$ yields $\kappa d_1=\Rea C$ and, at $d_1=0$,
$\kappa d_2=\Rea B$. The frequency correction of order four
contributes only to the imaginary part.

The exact calculation in
\path{code/finite_amplitude_hysteresis.py} uses polynomials in $t$
over the Gaussian rationals, splitting each cosine equally over
the two spatial signs. It doubles the positive spatial coefficient
in the final projection. The polynomial $\Rea C$ has degree two
and signs $+,-$ at the endpoints of $I_-$ and $-,+$ at those of
$I_+$. Thus both zeros are simple. Evaluating the degree-four
polynomial $\Rea B$ termwise over the two closed intervals gives
respectively
\[
 (-7.01\,10^{-6},-6.98\,10^{-6}),\qquad (-390,-388)
\]
as strict enclosures. The polynomial formula for $B$ is used only
at the cubic zeros. Simplicity, compactness and analytic dependence
of the jets continue exactly two roots of $d_1$ with $d_2<0$
to all sufficiently small positive $\eps$.

\emph{Stability and coexistence.}
On the two-dimensional attracting center manifold take a radial
section and divide the radial return displacement by its initial
radius. At radius zero its $\mu$ derivative at the crossing is
$-2\pi\kappa<0$ by the linearized return, with $\kappa$ now the
finite-system slope magnitude. This sign persists near zero.
Along periodic solutions the section radius is a smooth positive
multiple of $\eta$ to leading order, with strictly positive
derivative after a choice of section orientation. Differentiating
the zero displacement along this curve shows that the nontrivial
return multiplier is close to one and its difference from one
has the sign of $\partial_r\mu$. All
complementary directions decay by the spectral gap and local
attraction of the center manifold. At a cubic zero the leading
quintic radial displacement therefore has the sign of $d_2$,
since the divided displacement is a positive factor times the
branch value of $\mu$ minus the actual parameter. This also proves
nondegeneracy in the two parameters since $\partial_t d_1\ne0$
and $\kappa>0$.

On the side $d_1>0$, arbitrarily close to either zero, the branch
has a strict maximum at $r=-d_1/(2d_2)+o(d_1)>0$ by the implicit
function theorem. Between one and this maximum there are two
nearby positive radii, the smaller unstable and the larger stable.
The equilibrium is stable there by the negative crossing slope.
For each fixed $\eps>0$, positivity of the equilibrium permits
shrinking the neighborhoods to ensure positivity of both periodic
waves. Their leading spatial harmonic makes them nonconstant.
\end{proof}

\section{Standing and travelling wave selection at fixed dispersion}
\label{sec:isospectral-selection}

Consider the same single-site cycle on the circle
$\R/(2\pi\mathbb Z)$. Here the two directions of propagation are
independent. Even the full family of linearized operators, up to a
constant change of variables, can leave the stable wave type undecided.

\begin{theorem}[Two switches at fixed dispersion]\label{thm:isospectral-selection}
Let $\nu=2+\sqrt3$ and $M=\nu^2$. For every $R$ in some right
neighborhood $(M,M+\eta)$ and all sufficiently small
$\eps>0$ depending on $R$, there is a family of positive one-site
kinetics indexed by $1\le r\le10$ with the two mobility triples
$(R,1,R)$ and $(1,R,1)$. For every diffusion multiplier $\mu$
the linearizations at the indicated equilibria are mutually similar,
including on the fixed-mass tangents. The catalytic current is one
and the total substrate concentration is the same throughout the
family. The enzyme totals may depend on $r$.

At $\mu=1$ the first spatial harmonic has an isolated transverse
$O(2)$ Hopf crossing. There are exactly two simple zeros
$r_-<r_+$ of the cubic wave-selection coefficient in $[1,10]$.
For each fixed $r$ outside these zeros, sufficiently close to onset
on the side $\mu<1$, both standing and travelling waves exist and
are positive. For $r<r_-$ or $r>r_+$ the standing waves are locally
exponentially orbitally stable and the travelling waves unstable.
For $r_-<r<r_+$ the two directions of travelling waves are stable
in this same sense and the standing waves unstable. Stability is on
the corresponding mass leaf modulo translations in space and time.
The two zeros satisfy
\[
 \lim_{R\downarrow M}\lim_{\eps\downarrow0} r_\pm
      =\frac{\nu}{8}(11\pm\sqrt{57}).
\]
The assertion concerns local selection at onset. It makes no stability
claim at the two cubic degeneracies or at a common nonzero amplitude
uniformly up to them.
\end{theorem}

\begin{proof}
The two travelling directions give two complex amplitudes. We vary
the kinetics so that in common coordinates only the quadratic reaction
terms change. The difference between the cubic coefficients for
interaction with the same and the opposite direction then depends
at most quadratically on $r$. Its two simple zeros will exchange
the stability of standing and travelling waves.

Number the arms $j=1,2$ as in Section~\ref{sec:prescribed}. Write $d_j$ for the common
substrate and complex mobility and $e_j$ for the enzyme mobility.
Set
$\delta_1=6-5/r$, $\delta_2=1$. For arm $j$ abbreviate
$\delta=\delta_j$ and $g=g_j$. Choose association, unbinding
and catalytic constants and equilibrium concentrations by
\[
\begin{aligned}
 k^+&=\frac{g}{\eps^3(6-\delta)},&
 k^-&=\frac{6-\delta-1/\delta}{\eps},&
 c&=\frac{1}{\delta\eps},\\
 S^*&=\eps(6-\delta),&
 E^*&=\frac{\delta(6-\delta)\eps^2}{g},&
 C^*&=\delta\eps .
\end{aligned}
\]
Indeed $1\le\delta\le11/2$ gives $k^->0$, the association flux is
$\delta(6-\delta)=(k^-+c)C^*$, and $cC^*=1$. Each arm has
$S^*+C^*=6\eps$.

\emph{Exact conjugacy of the linearizations.}
Write $[Z]=Z-Z^*$ and introduce
\[
 X_j=\frac{[S_j]+[C_j]}{\eps},\qquad
 T_j=\frac{[E_j]+[C_j]}{\delta_j\eps^2},\qquad
 W_j=\frac{[C_j]}{\delta_j\eps^2}.
\]
With $A_j=\partial_t-\mu d_j\Delta$,
$B_j=\partial_t-\mu e_j\Delta$ and $k\ne j$, the exact equations are
\[
\begin{aligned}
 A_j X_j&=W_k-W_j,\\
 B_j T_j&=(B_j-A_j)W_j,\\
 \eps^2 A_j W_j
   &=X_j+g_j(T_j-W_j)-6\eps W_j\\
   &\quad +g_j\left[\frac{X_j-6\eps W_j}{6-\delta_j}
                           +\eps W_j\right](T_j-W_j).
\end{aligned}
\]
For example $[S_j]=\eps(X_j-\delta_j\eps W_j)$ and
$[E_j]=\delta_j\eps^2(T_j-W_j)$ give the last product directly.
The mean constraints are $\overline{T_j}=0$ and
$\overline{X_1+X_2}=0$. The linear system and these constraints
are independent of $r$. Its quadratic part is affine in $r$.

At $r=1$ both $\delta_j=1$, so $x_j=c_j=1/\eps$,
$u_j=4/\eps$ and $y_j=g_j/\eps^2$. These are exactly the data of
Section~\ref{sec:prescribed}. The same gains $g_1(\eps),g_2(\eps)$
with limits $p,q$ therefore work for every $r$. The crossing at
$m=1,w=i\sqrt R$ has negative slope, the mean tangent is stable,
and every $m>1$ is stable. On the circle the pair occurs at both
$k=1$ and $k=-1$. We retain $U=w+m$, $V=w+Rm$ for $m=\mu k^2$.

\emph{The two coefficients to compare.}
Put $z=i\sqrt R$. Normalize the leading $X_1$ component at each
critical mode to one and use unnormalized exponentials
$e^{\pm i\xi}$ in space. Write $c_s,c_c$ for the self and cross
coefficients of the two complex amplitudes $A,B$ in the cubic
normal form
\[
 \dot A=\lambda A+c_s A|A|^2+c_c A|B|^2+\cdots ,
 \qquad
 \dot B=\lambda B+c_s B|B|^2+c_c B|A|^2+\cdots ,
\]
where the cubics are evaluated at onset and $\lambda(1)=z$.
Write $c_N$ for the cubic with the ordinary cosine convention.
Since $A=B=C/2$ gives the leading profile $C\cos\xi$,
\[
 4c_N=c_s+c_c,\qquad c_s-c_c=2c_s-4c_N .
\]
For each fixed finite $\eps$ these cubics are polynomials in $r$ of
degree at most two. The linear solves and critical projection are
independent of $r$, and each cubic contribution contains exactly two
uses of the affine quadratic nonlinearity. Spatial products at order
two have modes zero and two, so no quadratic term is resonant.

\emph{A scalar formula in the iterated limit.}
First let $\eps\downarrow0$ for fixed $R>M$. The fast equations
give
\[
 T_j-W_j=-\frac{X_j}{g_j(1+\chi_j X_j)},\qquad
 (\chi_1,\chi_2)=(r/5,1/5).
\]
Only the Taylor coefficients through order three are used. Their
convergence follows by implicit elimination in each fast equation
through degree three. The nonresonant inverses converge by the
quartic spectral test. At resonance the projection is the residue
of the inverse pencil at its simple pole, continuous by contour
integration on a small isolating circle. The
fast pivots tend to $p,q>0$ at fixed $R$, and the prescribed mean
constraints apply at zero temporal frequency too.

Set $P=V/U$ as a multiplier at the output mode, using $P=1$ on
the spatial mean. Addition of the two substrate equations gives
$X_2=-P X_1$, also at the mean by the mass constraint. In the first
arm the enzyme equation gives $W_1=P^{-1}(W_1-T_1)$, and in the
second $W_2=P(W_2-T_2)$. These relations on the mean follow from
$\overline T_j=0$. Multiplying the first substrate equation by $q$,
writing $X=X_1$ and $\theta=q/p$, gives the scalar symbol and forcing
\[
\begin{aligned}
 D(m,w)&=qV+\theta/P+P^2,\\
 DX&=\tfrac15\big[\theta r P^{-1}(X^2)-P((PX)^2)\big]\\
   &\quad-\tfrac1{25}\big[\theta r^2 P^{-1}(X^3)+P((PX)^3)\big]
                 +O(X^4).
\end{aligned}
\]
Here each multiplier acts after the product inside its parentheses.
This equation is used coefficient by coefficient.

Now let $R\downarrow M$. Then $q\to0$, $\theta\to\nu^3$,
$z\to i\nu$. In the rest of the calculation use those limiting
values. At the fundamental let
\[
 P_*=P(1,z)=\nu(1-i\sqrt3)/2,\qquad
 D_w=3P_*(1-M)/(1+z)^2 .
\]
Indeed $P_*^3=-\theta$, so $D_w\ne0$. At second order the relevant
values of $P$ are $1,M,Q$ with $Q=(z+2M)/(z+2)$. None has cube
$-\theta$, as the first two are positive and $|Q|>\nu$. Thus even
though the gains vanish in this second limit, all the displayed
scalar responses and the critical residue extend regularly.

Let $h_{m,j}$ denote five times the quadratic $X$ response for the
ordinary cosine, at spatial strength $m$ and temporal frequency $jz$.
For the constant and second temporal harmonics one obtains
\[
\begin{aligned}
 h_{0,0}&=\frac{r\theta-M}{\theta+1},&
 h_{4,0}&=\frac{r\theta/M-M^2}{\theta/M+M^2},\\
 h_{0,2}&=\frac{r\theta-P_*^2}{2(\theta+1)},&
 h_{4,2}&=\frac{r\theta/Q-QP_*^2}{2(\theta/Q+Q^2)} .
\end{aligned}
\]
Put $L(a,b)=r\theta/P_*-P_*ab$,
$N=r^2\theta/P_*+MP_*^2$ and abbreviate
\[
\begin{aligned}
 B_{0,0}&=L(P_*,1)h_{0,0},&
 B_{4,0}&=L(P_*,M)h_{4,0},\\
 B_{0,2}&=L(\overline{P_*},1)h_{0,2},&
 B_{4,2}&=L(\overline{P_*},Q)h_{4,2}.
\end{aligned}
\]
Projection by the simple pole of $1/D$ now gives
\[
\begin{aligned}
 25D_w c_N&=2B_{0,0}+B_{4,0}+2B_{0,2}+B_{4,2}-\tfrac94 N,\\
 25D_w c_s&=4B_{0,0}+4B_{4,2}-3N .
\end{aligned}
\]
For the cosine, the second spatial harmonic contributes one half
when multiplied back into the first mode. The direct cubic has
three temporal choices and spatial weight $3/4$. For a single
travelling exponential the only second-order terms are the constant
and the double space-time harmonic, both twice the corresponding
cosine coefficients. Their products return with weight one, as
does the direct cubic.

\emph{Evaluation without a parameter sweep.}
Since $\theta/P_*=-P_*^2$ and
$P_*^2/D_w=-2i\nu/(3\sqrt3)$, the terms $N,B_{0,0},B_{4,0}$
have zero real part after division by $D_w$. The other two give
\[
 \Rea\frac{B_{0,2}}{D_w}=-\frac{r\nu^2}{18},\qquad
 \Rea\frac{B_{4,2}}{D_w}
     =-\frac{2\nu}{135}\big(r^2+\tfrac{19}4\nu r+\nu^2\big).
\]
For the first identity use $(\theta+M)/(\theta+1)=\nu/3$.
For the second, put $\zeta=P_*^2/M=(-1-i\sqrt3)/2$ and
$W=Q/\nu=(i+2\nu)/(2+i\nu)$. Then
\[
 \frac{B_{4,2}}{D_w}=-\frac{P_*^2}{2D_w}
 \frac{r^2+\nu r(W/\zeta-\zeta W^2)-\nu^2W^3}{1+W^3}.
\]
Multiplication by the conjugate denominator and $\nu^2=4\nu-1$
give
\[
 \operatorname{Im}\frac1{1+W^3}=\frac{2\sqrt3}{45},
 \qquad
 \operatorname{Im}\frac{W/\zeta-\zeta W^2}{1+W^3}
       =\frac{19\sqrt3}{90}.
\]
Consequently with $K_*=8\nu/3375$ the limiting coefficients satisfy
\[
\begin{aligned}
 \Rea c_s&=-K_*\big(r^2+\tfrac{19}4\nu r+\nu^2\big),\\
 \Rea(c_s-c_c)&=-K_*\big(r^2-\tfrac{11}4\nu r+\nu^2\big),\\
 \Rea c_N&=-\tfrac14 K_*\big(r^2+\tfrac{49}4\nu r+\nu^2\big).
\end{aligned}
\]

\emph{Return to the periodic PDE.}
The first and last expressions are strictly negative on $[1,10]$,
and the middle one has exactly the two simple interior roots stated
in the theorem. Convergence of the three quadratic polynomials is
coefficientwise, since it suffices to evaluate at any three distinct
values of $r$. Hence the two strict signs and two simple roots persist
first for $R$ just above $M$ in the limiting calculation, then for all
sufficiently small positive $\eps$ at each such $R$.

Fix these finite parameters and $r\ne r_\pm$. The positive diagonal
parabolic system on the periodic $H^1$ mass leaf has a smooth local
center reduction with the translation and reflection action by
Proposition~\ref{prop:pdehopf}. The spectral complement is
strictly stable, including the homogeneous mass tangent. Write
$\sigma=\Rea\lambda(\mu)>0$ for $\mu$ just below one,
$s=\Rea c_s$, $b=\Rea c_c$. The $O(2)$ Hopf theorem
\cite[Chapter~XVII, \S\S3--4]{GolubitskyStewartSchaeffer1988} yields the
standing and travelling branches. To leading order their squared
nonzero amplitudes are $-\sigma/(s+b)$ and $-\sigma/s$, respectively.
Both radial exponents are $-2\sigma+o(\sigma)$. For standing waves
the amplitude difference has exponent
$-2\sigma(s-b)/(s+b)+o(\sigma)$, of the sign of $s-b$.
For travelling waves the opposite direction has real growth rate
$\sigma(1-b/s)+o(\sigma)$, of the opposite sign. All remaining
center directions on a stable branch are translations, with one
independent phase for a travelling wave and two for a standing wave.
The spectral gap off the center therefore gives precisely the
asserted orbital stability or instability on the mass leaf.
Closeness to the positive equilibrium in $H^1$ gives positivity.
\end{proof}

\subsection{The width of the selection interval}

How far above $M=7+4\sqrt3$ does the travelling regime persist?
We now fix $R$ before sending $\eps$ to zero. The resulting threshold
concerns this particular kinetic family.

\begin{proposition}\label{prop:contrast-window}
For this family there is a limiting contrast
$14.28655<R_*<14.28656$. For each fixed $M<R<R_*$ the two switches
in Theorem~\ref{thm:isospectral-selection} persist for sufficiently
small positive $\eps$. For each fixed $R>R_*$ and sufficiently small
positive $\eps$, only the standing waves are stable at onset among
the two wave types for $1\le r\le10$.
\end{proposition}

\begin{proof}
Take just the first limit $\eps\downarrow0$ in the scalar calculation.
In the formulas for $B_{m,j}$ and $N$ replace $M$ by $R$, put
$z=i\sqrt R$, $P_*=(z+R)/(z+1)$, $Q=(z+2R)/(z+2)$ and retain
$\theta=q/p$. In each $h_{m,j}$ add $q(jz+mR)$ to
$\theta/P+P^2$ in its denominator before the temporal factor.
Use
\[
 D_w=q+(2P_*-\theta/P_*^2)(1-R)/(1+z)^2 .
\]
Write $F=\Rea c_s$, $G=4\Rea c_N$ and $H=2F-G=\Rea(c_s-c_c)$.
These are quadratics in $r$ with rational functions of $R$ as
coefficients. The following sign checks in \path{code/selection_windows.py}
use the even part in $z$ with $z^2=-R$. Clear denominators after
checking their strict positivity by shifting $R=13.9+x$.

Every coefficient of $F,G$ and both values $H(1),H(10)$ has negative
numerator coefficients after this shift. The numerator of
$\operatorname{disc}_r H$ has two sign variations. At the four rational
arguments $14.28655,14.28656,25,26$ its signs are $+,-,-,+$.
Thus both zeros are simple. For $13.9<R<14.3$ the derivatives
$H'(1),H'(10)$ have signs $+,-$ by coefficient signs after substituting
$R=13.9+0.4x/(1+x)$ and clearing powers of $1+x$. Thus the first
discriminant zero is a collision inside the interval. From there
to $25$ the discriminant is negative. For $R\ge25$, shifting by
$25$ gives $H'(1)<0$, so a concave quadratic decreases on the
interval and a convex one is bounded above by its endpoint maximum.
This excludes a return at the second discriminant zero.
Coefficientwise convergence gives the result at each fixed contrast
away from $R_*$. For instance the limiting switch pairs lie in
$(1.695,1.696),(8.520,8.521)$ at $R=13.95$ and
$(3.121,3.122),(6.580,6.581)$ at $R=14.2$.
\end{proof}

\paragraph{The kinetic scale.}
The requirement that the gains remain real already restricts $\eps$.
For the two modules write $N_1=C+gA$, $N_2=D+hB$ at the prescribed
crossing. Then $\operatorname{Im}[(1-N_1D)\overline{N_1B}]=0$.
This quadratic in $g$ must have nonnegative discriminant.
For the hysteresis example and for the three contrasts below,
substitution $\eps=x/(1+x)$ in the discriminant and multiplication
by $(1+x)^8$ give a positive constant and eight strictly
negative higher coefficients.
Bracketing the unique positive zero gives the following necessary
upper bounds for $0<\eps<1$.
\[
\begin{array}{c|cccc}
 &\text{hysteresis}&R=13.95&R=14.2&R=14.3\\ \hline
 \eps\ \text{at most}&4.455\,10^{-8}&5.109\,10^{-9}&
 7.637\,10^{-7}&1.407\,10^{-6}
\end{array}
\]
These bounds apply to the prescribed frequency and parametrization.
They do not give a sufficient range of positive gains or a uniform
amplitude of stability.
\section{Four choices with the same masses and the same dispersion}
\label{sec:four-selection}

By Proposition~\ref{prop:one-inverse-masses} the one-site dispersion polynomial and the three masses
leave at most four choices when each complex shares the mobility of its
substrate. Here all four occur. They differ in which waves attract, and
in whether a stable wave coexists locally with the stable equilibrium.

\begin{theorem}[Wave selection on the circle]\label{thm:four-selection}
On the circle of length $2\pi$ consider the one-site cycle with diffusion
multiplier $\mu$ and mobilities $(a_j,e_j,a_j)$ on $(S_j,E_j,C_j)$,
where
\[
 (a_0,a_1,e_0,e_1)=(200,1/1000,1/1000,1/2).
\]
There are positive data with precisely four realizations having the same
three masses, mobilities and entire dispersion polynomial. Their
linearizations agree in current coordinates for all $\mu$.
At $\mu=1$ the first mode crosses at $\pm i$ with negative speed,
with only the multiplicity from spatial reflection. The complement
on the mass leaf is strictly stable. Index the two choices on each arm in the order
given below. The pairs $(1,1)$ and $(2,1)$ select standing waves,
and $(1,2)$ and $(2,2)$ select travelling waves. Only $(1,1)$ exhibits
hysteresis (Figure~\ref{fig:fixed-selection}).
The three ordinary entries give the indicated orbitally asymptotically
stable waves for $\mu<1$ near one, with the other type unstable.
For $(1,1)$ a stable standing branch passes through $\mu=1$
at nonzero amplitude and ends at a fold on the side $\mu>1$.
Between one and the fold, a stable equilibrium, an unstable small
standing wave and a stable larger standing wave coexist. For the other
entries only the equilibrium attracts locally there. The fold and
the amplitudes can be made arbitrarily close to onset. Stability is
on the prescribed mass leaf modulo translations in space and time.
\end{theorem}

\begin{figure}[!htb]
\centering
\includegraphics[width=\linewidth]{figures/fixed_dispersion_selection.png}
\caption{Four wave selections at one dispersion polynomial and fixed
masses. Rows and columns give the choices on arms zero and one.
Solid branches attract, dashed branches are unstable, and the shaded
region admits two attractors. These are schematic normal forms
$x=2y^2-y^4$ in the first panel and $x=-y^2$ elsewhere, with
$x$ proportional to $\mu-1$ and $y$ a rescaled amplitude. They
illustrate the signs checked by \protect\path{code/standing_hysteresis.py}.
They omit competing unstable waves and do not estimate the fold location.}
\label{fig:fixed-selection}
\end{figure}

\begin{proof}
\emph{The two choices on each arm.}
Let $\varepsilon>0$ be small, $L=1/\varepsilon$,
$(r_0,r_1)=(3/4,9/10)$ and $1772\le t\le1773$. Choose independently
in the displayed order
\[
 \lambda_0\in\{43/50,89/100\},\qquad
 \lambda_1\in\{1-1/t,9/10+1/t\}.
\]
Write $p_j>0$ for gains specified below. In the notation of Section~\ref{sec:one-isospectral}
take $x_j=L\lambda_j$, $y_j=Lr_j$ and use the catalytic, unbinding
and association rates
\[
 c_j=p_j/\lambda_j,\qquad
 u_j=L(1-\lambda_j)-c_j,\qquad
 k_j=Lr_j p_j/(1-\lambda_j).
\]
At unit catalytic current the equilibrium is
$(S_j^*,E_j^*,C_j^*)=(y_j/k_j,x_j/k_j,1/c_j)$.
All entries and rates are positive for sufficiently small $\varepsilon$
since the gains have finite positive limits. Directly,
\[
 S_j^*+C_j^*=1/p_j,\qquad
 E_j^*+C_j^*=\frac{\lambda_j(1+r_j-\lambda_j)}{r_j p_j}.
\]
The two choices on each arm sum to $1+r_j$. Thus the masses agree
across the four choices at every fixed $(\varepsilon,t)$. We choose
$t$ before fixing the common masses. The enzyme total on arm one
can change when choosing a different $t$.

Put $W_j=\delta(S_j+C_j)$, $H_j=c_j\delta C_j$,
$G_j=-c_j\delta E_j$. At spatial strength $m=\mu n^2$ and temporal
exponent $z$, let $A_j=z+ma_j$, $B_j=z+me_j$. The exact equations are
\begin{align*}
 A_j W_j+H_j-H_{1-j}&=0,\\
 (1+\varepsilon A_j)H_j+r_jG_j-p_jW_j&=F_j,\\
 B_j G_j-A_j H_j&=0.
\end{align*}
Here
\[
 F_j=-r_j\big[\big(t_j p_jW_j-(t_j-1)H_j\big)G_j\big],
 \quad t_j=(1-\lambda_j)^{-1}.
\]
Brackets extract the output harmonic of the physical product.
For the spatial mean replace the last pair of rows by $G_j=H_j$
and the first row for $j=1$ by $W_0+W_1=0$.
These equations follow by adding the free and bound equations for
each conserved species and expanding the binding term. Hence the
full linear pencil before imposing the mean constraints, as well as
its fixed-mass restriction, is common to all choices.

\emph{The isolated crossing.}
For $m>0$ and $\Re z\ge0$ put
\[
 T_j=(1+\varepsilon A_j+r_j A_j/B_j)^{-1},\qquad
 U_j=T_j/A_j,\qquad
 \mathcal L=1+p_0 U_0+p_1 U_1 .
\]
Linear solutions satisfy $W_j=(-1)^j(H_1-H_0)/A_j$ and
$H_j=p_jT_jW_j$. Thus $\mathcal L=0$ is an equivalent scalar
equation, with all eliminated pivots nonzero. Determine $p_j$ by
the two real equations $\mathcal L(i,1)=0$. At $\varepsilon=0$
the determinant of the columns $(\Re U_j,\Im U_j)^T$ is
between $3\cdot10^{-6}$ and $4\cdot10^{-6}$, and
\[
 157826<p_0<157827,\qquad 9.44<p_1<9.45 .
\]
The gains therefore extend analytically in $\varepsilon$.

Here are rational checks of isolation at $\varepsilon=0$. Substitute
$z=m\zeta$ and put $D_j=(\zeta+a_j)(\zeta+e_j+r_j(\zeta+a_j))$.
The cleared equation is
\[
 f=mD_0D_1+p_0(\zeta+e_0)D_1+p_1(\zeta+e_1)D_0=0.
\]
At $m=1$ the quartic is divisible by $\zeta^2+1$ and the remaining
quadratic has positive coefficients. At $m=1+h$ all coefficients
$f_j=[\zeta^j]f$ are positive for $h\ge0$. The constant term in
$h$ of $f_3f_2f_1-f_4 f_1^2-f_3^2 f_0$ vanishes. The coefficients
of $h,h^2,h^3$ lie respectively in
$(5,6)10^{15}$, $(2,3)10^{14}$ and $(8,9)10^{11}$.
Thus all $m>1$ are Hurwitz. At $(\zeta,m)=(i,1)$,
$-0.087<\Re(-f_m/f_\zeta)<-0.086$, also the slope for $z$.

For $\Re z\ge0$, $|T_j|\le1$ by positivity of $\Re(A_j/B_j)$.
Consequently any root for $m\ge1$ satisfies
$\max(|z|,m\min a_j)\le p_0+p_1$. This bound gives compactness
uniformly as $\varepsilon\to0$. On $m=0$ a right half-plane root
would have to satisfy
$z+\sum_j p_j/(1+r_j+\varepsilon z)=0$, impossible by real parts.
Simplicity, the negative slope and compactness now give the stated
isolation and stability for sufficiently small $\varepsilon>0$.
In particular the hypotheses of the four-realization bound in
Proposition~\ref{prop:one-inverse-masses} hold for the corresponding Neumann problem, so these four
choices exhaust the inverse data.

\emph{The coefficients at the crossing.}
Use complex exponentials in space and time, with leading field
\[
 \begin{gathered}
 q\,e^{i\theta}(Z_+e^{ix}+Z_-e^{-ix})+\text{complex conjugate},\\
 W_j(q)=(-1)^j/(i+a_j),\quad H_j(q)=p_jT_jW_j(q),
 \quad G_j(q)=A_jH_j(q)/B_j .
 \end{gathered}
\]
The multipliers here are at $(i,1)$. Write $s,b$ for the real parts
of the self and cross cubics in the two-amplitude Hopf equations,
and $c=s+b$. For standing waves $Z_+=Z_-$ the cubic is $c$, since
the spatial coefficient of each signed exponential is one. For a
travelling wave only the self cubic $s$ occurs. We compute $c$ and
$s$ separately and recover $s-b=2s-c$.

For reproducibility we give a short rational calculation of the
signs and the standing quintic. Set $\varepsilon=0$ for the calculation.
At spatial index $n$ and temporal index $l$, let $M_{nl}$ be the
six left-hand rows above evaluated at $(z,m)=(il,n^2)$ including
the replacements at $n=0$, with columns in paired order $W,H,G$
and rows in the displayed order. Let $D_n=\partial_z M_{nl}$.
All entries are Gaussian rational. Define
\[
 \mathcal A=\begin{pmatrix}M_{11}&D_1 q\\ e^T&0\end{pmatrix},
 \qquad e^T U=W_0(U).
\]
It is invertible by the simple root and the nonzero normalization.
To compute the standing coefficient put $Z_+=Z_-=1$ in the leading
field $U^{(1)}$. To compute the self coefficient put $Z_+=1,Z_-=0$
and stop after degree three. Use the following recursion, where
products are ordinary convolution in the two signed indices.
At degree $d=2,\ldots,5$ put the following coefficients in the
second pair of rows of $Y^{(d)}$, with the other entries zero,
\[
 -r_j\sum_{a=1}^{d-1}
 \big(t_jp_j W_j^{(a)}-(t_j-1)H_j^{(a)}\big)G_j^{(d-a)} .
\]
At degree three compute
\[
 \binom{U^{(3)}_{11}}{C}
 =\mathcal A^{-1}\binom{Y^{(3)}_{11}}0,\qquad \nu=\Im C .
\]
Thus $\Re C=c$ or $s$ respectively. For degrees four and five
replace each $Y^{(d)}_{nl}$ by
$Y^{(d)}_{nl}-il\nu D_n U^{(d-2)}_{nl}$.
At nonresonant indices through degree four set
$U^{(d)}_{nl}=M_{nl}^{-1}Y^{(d)}_{nl}$. Use reality and, for standing
waves, spatial evenness at the other resonant indices. At degree
five take
\[
 Q=\Re\left[\mathcal A^{-1}\binom{Y^{(5)}_{11}}0\right]_7 .
\]
Only indices $|n|,|l|\le\min(d,6-d)$ need be retained at degree $d$,
since the remaining factors can shift either index by at most $5-d$.

To justify the test, fix the coefficient $W_0$ at $(1,1)$ to its
leading multiple of the amplitude $a$. Let $\kappa>0$ denote the
negative of the crossing slope. On the standing branch write
$\mu=1+d_1 a^2+d_2 a^4+o(a^4)$. Applying the last row of
$\mathcal A^{-1}$ to the harmonic equations yields
$\kappa d_1=c$. In fact the multiplier on the frequency shift is
$i$, and the multiplier on the diffusion shift is minus the
eigenvalue derivative by differentiating the linear pencil.
At a zero of $c$, the order-two frequency shift is $\nu$ and the
diffusion shift vanishes. The order-three bordered solve is then
the actual resonant correction. The pencil is affine in $z$,
so the frequency correction in degrees four and five is just
the displayed subtraction. The order-four frequency shift again
has purely imaginary multiplier, giving $\kappa d_2=Q$.
Away from a zero of $c$, $Q$ is only a polynomial extension used
for interpolation.

\emph{Arithmetic bounds.}
For each fixed $\lambda_0$ let $v=t_1$. Its first choice is $t$,
the second $10t/(t-10)\in(10,11)$. The functions $c,s$ are quadratic
or lower in $v$, and $Q$ has degree at most four, since the nonlinearity
is affine in $v$ and each degree $d$ uses at most $d-1$ factors.
For a row with base $v_0$ the triples in this table are the floors of
the value, first forward difference and second forward difference
at $v_0$, with step one.
\[
\begin{array}{cc|rrr|rrr}
 \lambda_0&v_0&\multicolumn{3}{c|}{c}&\multicolumn{3}{c}{s}\\\hline
 .86&1772&-1386&8811&5&-1693077&1018&1\\
 .86&10&-6769386&-1124&5&-1653227&-1063&1\\
 .89&1772&-4760922&8491&5&-3232537&725&1\\
 .89&10&-10964965&-1444&5&-2677858&-1355&1
\end{array}
\]
For $Q$ in the first row the same solves at $v=1772,\ldots,1776$
give
\[
 \begin{gathered}
 -3.88\cdot10^{15}<Q(1772)<-3.87\cdot10^{15},\\
 |\Delta Q|<9\cdot10^{12},\quad
 |\Delta^2 Q|<2\cdot10^{10},\quad
 |\Delta^3 Q|<2\cdot10^7,\quad
 |\Delta^4 Q|<10^4 .
 \end{gathered}
\]
The checker \path{code/standing_hysteresis.py} replays the mass identities,
the linear tests and this finite recursion in exact arithmetic.
The interpolation identity
$P(v_0+x)=\sum_j\binom{x}{j}\Delta^jP(v_0)$,
$0\le x\le1$, now gives $s<0$ throughout. The difference $2s-c$
is negative in rows one and three and positive in rows two and four.
The sum $c$ is negative in the last three rows. In the first row
$c$ increases with derivative greater than $8800$ through a unique
zero in $(1772,1773)$, and $Q<0$ on this entire interval.

\emph{Persistence and stability.}
At positive $\varepsilon$ the fixed-mass parabolic center reduction
of Section~\ref{sec:pdehopf} applies. No center manifold is being asserted at
$\varepsilon=0$. Each of the finitely many inverses and bordered
solves above is regular there, including the mean by the substituted
mass rows. Hence the required Taylor coefficients extend analytically,
and the signs and the simple root persist for sufficiently small
positive $\varepsilon$. Fix such an $\varepsilon$ and denote the
continued root by $t_*$. On the reflection-fixed plane the ordinary
two-dimensional Hopf return map gives a smooth periodic branch in
$h=a^2$ to the required orders, just as in the one-site fold in
Theorem~\ref{thm:one-site-hysteresis}. The transverse crossing makes the derivative of the
divided radial displacement in $\mu$ strictly negative. Consequently
the sign of the nontrivial radial exponent on the branch equals
that of $\partial_h\mu$.

Choose $t>t_*$ sufficiently close. In the first row $d_1>0$ is
arbitrarily small and $d_2<0$. The graph has a simple maximum at
$h=-d_1/(2d_2)+o(d_1)$ and returns to $\mu=1$ at
$h=-d_1/d_2+o(d_1)$. This proves the claimed fold and radial signs.
In the full periodic problem the amplitude difference exponent along
a standing wave is $2(s-b)h+o(h)$, uniformly as $t\to t_*$.
Indeed the cubic amplitude equations have real growth rates
$\sigma+s|Z_\pm|^2+b|Z_\mp|^2$, where $\sigma$ is the critical
real part. Subtracting these rates and linearizing about equal
amplitudes gives the stated exponent, with the two translations
neutral. Equivalently, on the odd reflection subspace the spatial
translation multiplier is one and the trace to this order gives
the remaining exponent. Thus radial stability in the first row
implies stability to all periodic perturbations on the mass leaf.
For the other rows, $s<0$ and $s+b<0$ make both branches supercritical.
The standing difference exponent has the sign of $s-b$, while
the transverse travelling exponent is $\sigma(1-b/s)+o(\sigma)$
of the opposite sign. These signs prove the selection table.
The periodic orbits are positive by closeness to the strictly
positive equilibrium. All comparisons use the same fixed $t$,
including the interval of diffusion multipliers exhibiting
hysteresis. The local exclusion of other recurrent waves follows
below.
\end{proof}

\begin{proposition}[Excluding recurrent mixed modes near this crossing]
\label{prop:four-mixed-exclusion}
In a sufficiently small neighborhood of the four crossings above,
any recurrent trajectory remaining in the neighborhood is the
equilibrium, a standing wave or a travelling wave. This also holds
at the standing fold degeneracy. The assertion is local and does
not exclude mixed dynamics when $s-b$ or $s$ vanishes.
\end{proposition}

\begin{proof}
A recurrent trajectory staying nearby lies on the attracting center
manifold. Use the smooth rotation- and reflection-equivariant cubic
Hopf normal form with coordinates $A,B$ of spatial weights $1,-1$.
At nearby parameters the coefficients vary smoothly and the linear
part is $(\sigma+i\omega)I$ with $\omega>0$. At degree three the
resonant terms in the first component are
$A(c_s|A|^2+c_c|B|^2)$ and those in the second are obtained by
interchange. The other cubic terms are removed smoothly, since their
frequency divisors stay nonzero. Even degrees vanish by translation
through $\pi$. The remainder is $O((|A|+|B|)^5)$ with first derivative
of order four. Write $s=\Re c_s$, $b=\Re c_c$, using their nearby
values, so $s<0$ and $s-b$ stays away from zero.

Put $R=|A|^2+|B|^2$, $d=|A|^2-|B|^2$. The set $d=0$ is invariant
because every point of it is fixed by some spatial reflection.
The equations imply
\[
 R'=2\sigma R+(s+b)R^2+(s-b)d^2+O(R^3),\qquad
 d'=d(2\sigma+2sR+O(R^2)).
\]
For the second remainder, the difference vanishes at equal moduli.
On rescaling to the unit sphere its angular derivative is $O(R^3)$
and distance to equal moduli is bounded by a constant times $|d|/R$,
giving the factorization. For $R>0$ and $d\ne0$, set $v=|d|/R$.
Then
\[
 v'=v R\big((s-b)(1-v^2)+O(R)\big).
\]
For any fixed small $\gamma>0$, after shrinking the neighborhood
this derivative has strict constant sign on $0<v\le1-\gamma$.
A recurrent trajectory off $d=0$ must therefore stay in
$v>1-\gamma$, since every intermediate level can be crossed in only
one direction. On $d=0$ the reflection plane reduces the problem to
the planar return map, whose recurrent nonzero points are periodic.

Interchange the amplitudes if needed to have $|A|>|B|$ in the
remaining cone. There $R'=2R(\sigma+(s+O(\gamma+R))R)$.
Recurrence forces $\sigma>0$ and
$R/\sigma=-1/s+O(\gamma+\sigma)$ throughout. Indeed outside this
band a level of $R$ can be crossed only in one direction, by the
strict upper and lower bounds from the radial equation. In the
quotient by spatial translation use
\[
 a=|A|/\sqrt{\sigma},\qquad w=B e^{i\arg A}/\sqrt{\sigma}.
\]
Thus $a$ is close to $1/\sqrt{-s}$ and $|w|=O(\sqrt\gamma)$.
On a fixed ball around this point the equations are
\begin{align*}
 a'&=\sigma a(1+s a^2+b|w|^2)+O(\sigma^2),\\
 w'&=2i\omega w+\sigma w\big(1+c_c a^2+c_s|w|^2
             +i\Im(c_s a^2+c_c|w|^2)\big)+O(\sigma^2)
\end{align*}
with the same orders in one derivative. Dividing the first equation
by $\sigma$ in the stationary problem gives an invertible linearization
at $(1/\sqrt{-s},0)$ in the limit. The nearby quotient equilibrium
$(a_*,w_*)$ is the travelling wave.
For $\chi=\operatorname{sign}(1-b/s)$ the function
\[
 -(a-a_*)^2+\chi |w-w_*|^2
\]
has strictly positive derivative off this equilibrium throughout a
sufficiently small fixed ball. Indeed the constant rotation contributes
zero, while after division by $\sigma$ the leading quadratic terms in
the derivative are
$4(a-a_*)^2+2|1-b/s||w-w_*|^2$.
The derivative bounds make the error arbitrarily small relative to
the squared distance by choosing the ball small and then $\sigma$
small. Choose $\gamma$ small enough to place the recurrent orbit in
this ball. Strict increase precludes recurrence except at the quotient
equilibrium, proving the claim.
\end{proof}

\section{Independent Hopf signs at prescribed frequencies}
\label{sec:independent-hopf-signs}

One can amplify the equal-mass ambiguity of Theorem~\ref{thm:four-realization-cubics} inside one
strongly connected graph. The key is to allow a module to lose
substrate at its unchanged arm. This separates its unstable band
from zero. A directed cycle restores conservation without changing
the limiting cubic at either end of the band.

\begin{theorem}[Independent choices of Hopf criticality]\label{thm:independent-hopf-signs}
Fix $b\ge1$, distinct $\mu_1,\ldots,\mu_b\in(1,2)$ and arbitrary
$\omega_1,\ldots,\omega_b>0$. There is a strongly connected
private-enzyme graph on $2b+1$ substrates with $8b+3$ species,
of substrate in-degree and out-degree at most two, having at least
$2^b$ positive realizations with identical assigned diffusivities,
all conserved masses identical and the same polynomial
$\det(zI-J+mD)$, including its conservation factors.

For $m>0$ the set where $J-mD$ has a root with positive real
part consists of $b$ disjoint open
intervals in $(1,2)$, one ending at each $\mu_j$. At that endpoint
the crossing pair is $\pm i\omega_j$. At either endpoint of each
interval the first Neumann mode on $(0,\pi)$ under diffusion $mD$
has a simple transverse Hopf crossing and the remaining fixed-mass
spectrum is strictly stable. Independently for each interval, one
may prescribe either stable supercritical standing waves at both
ends or unstable subcritical standing waves at both ends.
The assertions about waves are local at each crossing.
\end{theorem}

\begin{proof}
\emph{The two choices.}
In the six-species cycle of Section~\ref{sec:one-isospectral}, each substrate $S_i$
converts to $S_{1-i}$ through its own enzyme $E_i$ and complex
$C_i$. Extend the equal-mass family and take $r\in\{6/5,18/5\}$.
The arm data are
\[
 \begin{aligned}
 (x_0,y_0,u_0,c_0)&=(8000r,6400,32000-8000r-8000/r,8000/r),\\
 (x_1,y_1,u_1,c_1)&=(200,Y,U,200),
 \end{aligned}
\]
where
\[
 (Y,U)=\frac{(141136246653271032425,1502161881116216278)}
 {6014026336972797}.
\]
Both unbinding rates $u_i$ are positive. On arm $i$ the association
rate is $k_i=y_i x_i c_i/(u_i+c_i)$, catalysis has rate $c_i$ and
$(S_i^*,E_i^*,C_i^*)=(y_i/k_i,x_i/k_i,1/c_i)$.
Put $P_i=x_i c_i$, $L_i=x_i+u_i+c_i$.
The two choices agree in $P_i,L_i,y_i$, in the free concentration
$S_1^*=S_*$, and in
\[
 S_i^*+C_i^*=L_i/P_i,\qquad
 E_i^*+C_i^*=x_i(L_i+y_i-x_i)/(P_i y_i),
\]
since the two $x_0$ sum to $L_0+y_0$.

In coordinates $(W_i,V_i,H_i)=(\delta(S_i+C_i),c_i\delta E_i,
c_i\delta C_i)$ on each arm put $s=W_1-H_1/200$.
Temporarily subtract $g s$ from the second substrate row for $g>0$.
The exact reaction field is
\[
 \begin{aligned}
 \dot W_i&=H_{1-i}-H_i-\mathbf1_{i=1}g s,\qquad
 \dot V_i=-\dot H_i,\\
 \dot H_i&=P_iW_i+y_iV_i-L_iH_i+
 k_i(W_i-H_i/c_i)V_i .
 \end{aligned}
\]
Denote its linear part by $J_g$, Hessian by $B_r$, and put
$D_0=\operatorname{diag}(100,1,100,1,100,1)$. The free substrate
in the added term has the same coordinate formula for both choices.
The open module fixes the two mean enzyme totals only.

\emph{An arbitrarily narrow band.}
Write $f(z,t,g)=\det(zI-J_g+tD_0)=\sum_{j=0}^6 a_jz^{6-j}$ and
$H_j^f=\det(a_{2v-u})_{u,v=1}^j$, using zero outside the coefficient
range. Set $Q=10^{-51}H_5^f/t$. We give the rational arithmetic
details below. Every nonzero coefficient of $f,H_1^f,\ldots,H_4^f$
in $z,t,g$ is positive, as are those of all four Hurwitz minors
of $f(z,0,g)/z^2$ in $g$. The lowest total degree in $(z,t)$ of
$f$ is two, with all three quadratic coefficients positive at
$g>0$. There is a point
\[
 .483<t_*<.484,\qquad .256<g_*<.257,\qquad
 Q=Q_t=0,\quad Q_{tt}>0,\quad Q_g>0 .
\]
Near $g_*$ the degree-fourteen polynomial $Q$ in $t$ has positive
coefficients except at degree two, where the coefficient is negative.
Thus for $g<g_*$ sufficiently close there are exactly two positive
roots $t_-<t_+$, both simple and both tending to $t_*$.
Indeed there are two local roots by the strict minimum and at most
two by Descartes' rule. Since $H_6^f=a_6 H_5^f$, the polynomial is
Hurwitz outside the closed band on $t>0$. Inside the band it has
a root in the open right half-plane, since $H_5^f<0$ and an
imaginary pair would give $H_5^f=0$.

At each boundary, including the double contact, continuity from
the stable side and $a_6>0$ give a factor $z^2+\nu^2$. Multiplication
by this factor preserves the first four leading minors of the
monic quartic quotient by triangular column operations and
annuls the fifth minor. The
quotient is therefore Hurwitz, and
$\nu^2=a_6H_3^f/H_4^f$. The simple roots of $Q$ give transverse
crossings. Indeed in a smooth local factorization with pair
$\alpha\pm i\nu$, the fifth minor vanishes identically at
$\alpha=0$, so a nonzero derivative requires $\alpha'\ne0$.

\emph{Checking the contact and its two cubic signs.}
The checker \texttt{isospectral\_bands.py} reconstructs the
physical Jacobian before the coordinate change and verifies
the following bounds by rational arithmetic. Expanding the above
determinants, the numbers of nonzero monomials of $f,H_1^f,\ldots,
H_5^f$ are $40,3,9,22,44,72$, respectively. For the four minors
at $t=0$ after division by $z^2$ the counts are $2,3,4,4$.
For a short specification of the rational center $(t_0,g_0)$,
start at $(.483198,.256287)$ and repeat three times
\[
 x\longleftarrow 10^{-42}\left\lfloor
 10^{42}\big(x-F'(x)^{-1}F(x)\big)+\tfrac12\right\rfloor,
 \qquad F=(Q,Q_t)^T ,
\]
rounding componentwise. Substitution at the resulting rationals gives
\[
 \begin{gathered}
 |Q|,|Q_t|<10^{-40},\quad 6.09<Q_g<6.11,\\
 12.51<Q_{tt}<12.53,\quad 14.26<Q_{tg}<14.28,\\
 \min_{0\le j\le14}|[t^j]Q(t,g_0)|>10^{-26},
 \qquad [t^j]Q(t,g_0)<0\ \Longleftrightarrow\ j=2 .
 \end{gathered}
\]
Each of $Q,Q_t,Q_g,Q_{tt},Q_{tg}$ has coefficient absolute sum
below $121$. Hence on the box $|t-t_0|\le2\cdot10^{-36}$,
$|g-g_0|\le10^{-36}$ their variation is below $10^{-31}$
by the degree bound. The same variation bound holds for each
coefficient of $Q$ in $t$. Throughout the box $Q_t$ is negative on
the left face and positive on the right, since $2(12.5)>14.3$.
For each $g$ its unique zero gives the minimum of $Q$ in this
$t$ interval. On the lower face $Q<0$ and on the upper face
$Q>0$, by $Q_g>6$ and $|Q_t|<10^{-30}$ there.
This proves existence and the coefficient signs at the contact.

For the next check let $\nu_0$ be the nearest multiple of $10^{-42}$
to $\sqrt{a_6H_3^f/H_4^f}$ at the rational center. Use the same
box and $|\nu-\nu_0|\le10^{-32}$, which contains the contact
frequency by substitution in the positive-coefficient ratio.
Let $A_{lk}=li\nu I+ktD_0-J_g$, $T=\operatorname{adj} A_{11}$
and $e$ be the third unit vector. Use
\[
 q=Te/T_{33},\qquad p^T=e^TT/\operatorname{tr} T .
\]
At the contact these normalize $q_{H_0}=1$, $p^Tq=1$ by the
rank-one spectral projection. Write $N$ for $A_{00}$ with rows
two and five replaced by $V_i+H_i=0$ on their respective arms.
Let $v=B_r(q,\bar q)/2$, $w=B_r(q,q)/4$ and $v'$ be $v$ with
entries two and five zero. Compute
\[
 \begin{gathered}
 h=N^{-1}v'+\tfrac12 A_{04}^{-1}v,\qquad
 d=A_{20}^{-1}w+\tfrac12 A_{24}^{-1}w,\\
 c=p^T\big(B_r(q,h)+B_r(\bar q,d)\big).
 \end{gathered}
\]
This is the ordinary cosine cubic of Section~\ref{sec:pdehopf}, with the two
enzyme constraints in the steady mean solve. The substrate mean
is free in this solve.
\[
 \begin{array}{c|cc}
 r&6/5&18/5\\ \hline
 \operatorname{Re}c&(-.49,-.47)&(194,195)
 \end{array}
\]
For reproducibility, all six real parts of
$T_{33},\operatorname{tr}T,\det N,\det A_{04},\det A_{20},\det A_{24}$
have magnitude above $10^{11}$, with signs $+,-,+,+,-,+$.
To verify these inequalities and the table use real rational
intervals for each component, complex division by multiplication
by the conjugate followed by division by the sum of the two
component squares, and inverse matrices by adjugate over determinant.
Expand determinants along the first row recursively, with empty
determinant one. In $B_r(a,b)$ take the $H_i$ entry to be
$(k_i a_{W_i}-(k_i/c_i)a_{H_i})b_{V_i}$ plus its interchange,
the $V_i$ entry its negative and the $W_i$ entry zero.
Thus the signs are strict and persist at both nearby simple edges.
The computation at contact only evaluates the cubic formula.
Transversality is needed at the two separated crossings.

\emph{Connecting the modules.}
Choose $g<g_*$ sufficiently close that the closed intervals
$[\mu_j t_-/t_+,\mu_j]$ are pairwise disjoint inside $(1,2)$.
In copy $j$ multiply association rates by $\gamma_j^2$, other
kinetic rates by $\gamma_j$, and equilibrium concentrations by
$1/\gamma_j$. Multiply deviations by $\gamma_j$ before using
the current coordinates above, using the original $c_i$ in those
coordinates. Give the module diffusion
$\gamma_j d_j D_0$. With the indicated loss from arm one its
linearized mode matrix would be
$\gamma_j(J_g-md_jD_0)$.

To realize the losses, add a substrate $R$ and one directed cycle
through the free arm-one substrates of copies $1,\ldots,b$, in
order, then $R$ and back to the first copy. Every new edge has
a private enzyme and complex. Give all new species diffusivity
one. Set $R^*=gS_*/\epsilon$ and write $h=\gamma_j g$ for a new
edge leaving copy $j$, $h=\epsilon$ for the edge leaving $R$.
For an edge with source concentration $X^*$ set its association,
unbinding and catalytic rates, and its enzyme and complex values,
to
\[
 \epsilon,\qquad \epsilon^{-1},\qquad \epsilon^{-1},\qquad
 2h/\epsilon,\qquad \epsilon g S_* .
\]
Because $hX^*=gS_*$ these are equilibria of the binding equations
and all new currents are $gS_*$. Each original module is balanced.
All masses agree across the choices of $r$, including substrate
bound in the new complexes. Strong connectivity gives exactly
one total substrate and the individual enzyme totals as linear
conservation laws, by comparing the coefficients on binding and
catalysis. The current transformations commute with diffusion.
The new reactions use only the unchanged arm-one substrate and
$R$. Thus the entire unconstrained linear pencil in these coordinates
is identical for all choices at every positive $\epsilon$.

\emph{The limiting spectral and nonlinear calculations.}
The sum of each new enzyme and complex deviation solves the heat
equation. Its mean is fixed and its other modes are strictly
damped. The subspace where all these sums vanish is invariant
and contains the critical eigenvectors and all the forced solves.
There write $v=\delta C/\epsilon$ on each new edge and $a=\delta X$
for its unscaled source deviation. The exact equations are
\[
 \epsilon(\partial_t-m\partial_{xx})v
 =2h a-(2+\epsilon^2X^*)v-\epsilon^2 a v .
\]
The additions to the source and target reaction equations are
$-2h a+(1+\epsilon^2X^*)v+\epsilon^2 a v$ and $v$, respectively.
In the limit $v=h a$, so the return edge out of $R$ has zero
output. The remaining system is lower block triangular in copy
order, followed by $R$, whose diagonal mode entry is $-m$ for
the first spatial mode. The module blocks are exactly the indicated
loss matrices. For the mean eliminate $R$ by the total mass
constraint
\[
 \delta R+\sum_j (W_{0,j}+W_{1,j})/\gamma_j+
 \epsilon\sum_{\rm new}v=0
\]
and impose $V_i+H_i=0$. Thus the limiting mean is strictly stable
by the quartic test above. There is no separate substrate constraint
on a copy.

At an isolated crossing of copy $j$, earlier components of its
right eigenvector and later components of the transposed left
eigenvector vanish. All earlier components of the quadratic solves
vanish too, including in the mean by the preceding elimination.
Consequently the projected cubic is the single-copy value times
$\gamma_j>0$. This argument does not require the responses in later
copies to be small.

Initially take $d_j=t_+/\mu_j$ and
$\gamma_j=\omega_j/\nu_+$, where $\nu_+$ is the frequency at $t_+$.
At each desired upper endpoint the critical eigenvalue depends
analytically on the parameters through $\epsilon=0$, since the
new fast pivots are
$2+\epsilon^2 X^*+\epsilon(z+m)$ and the limiting root is simple.
At fixed $m=\mu_j$ its derivatives in $d_j,\gamma_j$ at zero are
$\gamma_j\mu_j\lambda'(t_+),i\nu_+$, where $\lambda$ is the
single-copy crossing eigenvalue. The other parameter derivatives
are zero by triangularity. The real Jacobian is invertible by
transversality. The implicit function theorem therefore adjusts
$d_j,\gamma_j$ together to keep all prescribed upper endpoints
and frequencies exact for small positive $\epsilon$. The lower
endpoints continue by transversality. All these choices are
independent of the nonlinear signs.

\emph{Excluding other bands.}
For $\operatorname{Re}z\ge0$, $m\ge0$ each fast pivot has real part
at least two. The eliminated linear equations give $|v|\le h|a|$.
At a largest slow component the remaining equations then give
$|z|+m\le C$ uniformly in small $\epsilon$, since all slow
diffusivities are bounded below and all slow reaction coefficients
are bounded. Here $m$ denotes a general spatial strength.
On compact sets the eliminated matrices converge analytically.
It remains to exclude escape towards $(z,m)=(0,0)$ along the
conservation roots.

After removal of the new heat sums, the limiting zero eigenvalue
has multiplicity $2b+1$, is semisimple and has invertible
complement on the fixed-mass space. Indeed the conserved means
give zero rows in mass coordinates and the remaining block is
Hurwitz. Use the same coordinates including the
$\epsilon\sum v$ term in total substrate before fast elimination.
For small $\epsilon$ the mass rows at spatial strength $m$ have
the form $z$ times the mass coordinates plus $m$ times a bounded
linear function. Eliminate the invertible complementary block near
zero. The mass pencil is $zI+mB(z,m,\epsilon)$ with $B$ analytic.
At $\epsilon=0$ its slopes $z/m$ are strictly in the left half-plane.
One is $-1$ from $R$, and for each module the slopes are positive
rescalings of the roots of the lowest quadratic part of
$f(z,t,g)$ at $t=1$. Both roots have negative real part.
This follows also by inserting $z=m\xi$ in the triangular
determinant and taking its leading power of $m$.
Boundedness of $B$ and continuity exclude any extra closed
right-half-plane roots near zero for $m>0$.
Compactness and simplicity at the limiting boundaries now give
exactly the stated bands. For the Neumann problem all higher modes
at the crossings have strength at least four.

Finally all quadratic harmonic solves and the projected cubic
continue under this fast elimination. At zero temporal and spatial
frequency use the mass rows above. Elsewhere the fast equations
are invertible coefficient by coefficient and their nonlinear
term tends to zero. At resonance the projection includes the
spectral derivative of the eliminated pencil, which converges to
the identity on the slow coordinates. Indeed differentiating
a Schur complement between its left and right null vectors
annihilates derivatives of the row and column transformations.
The strict cubic signs therefore persist simultaneously for the
finitely many choices and edges. The finite positive systems
satisfy Proposition~\ref{prop:pdehopf}, giving
the asserted local waves and their stability.
\end{proof}

\section{Scope and reproducibility}\label{sec:reproducibility}
Equal dispersion constrains the eigenvalues at every spatial scale.
Equality of the linearizations in common coordinates is a stronger
property, proved separately where used. The four-realization bound
requires the specified mobility equalities on a two-state graph.
The many-band construction changes the graph and the number of masses.
All the stability results concern a fixed domain and mass leaf.
The folds give local counts only.

In the verification archive, \texttt{make wave-classification-verify}
checks the two-state Neumann examples. Use
\texttt{make wave-selection-verify} for periodic selection, the
contrast window and independent bands. The two numerical figures
use separate illustration scripts outside the proof archive.
\section*{Declarations}

\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code),
Astra (OpenAI Codex) and Deep Review (Google) to assist with mathematical
exploration, proof development, manuscript revision and verification code.
The author reviewed and edited the content as needed and takes full
responsibility for the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}

The reserved Zenodo DOI for this paper is
\href{https://doi.org/10.5281/zenodo.25849029}{\nolinkurl{10.5281/zenodo.25849029}}.
The accompanying \path{verification.tar.gz} contains the exact
verifiers and their inputs. In the extracted directory containing
\path{SHA256SUMS}, run \texttt{make} to check the hashes and replay
the calculations in Section~\ref{sec:reproducibility}.

\bibliographystyle{plainurl}
\bibliography{references}
\end{document}